\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=22pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage[final,protrusion=true,expansion=true]{microtype}
\usepackage{enumitem,xcolor,fancyhdr,tikz,caption,flafter}
\usetikzlibrary{positioning,arrows.meta,calc,fit,backgrounds,decorations.pathreplacing,shapes.geometric}
\definecolor{ink}{HTML}{163954}
\definecolor{teal}{HTML}{087D78}
\definecolor{rust}{HTML}{AD4C2B}
\definecolor{pale}{HTML}{EDF6F6}
\colorlet{blue}{ink}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true,breaklinks=true,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Graph canonization parameterized by rank-width}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\atoms}{\mathcal A}
\newcommand{\F}{\mathbb F_2}
\newcommand{\up}[1]{{#1}^{\uparrow}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\rw}{\operatorname{rw}}
\newcommand{\cw}{\operatorname{cw}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\runningtitle}{Graph canonization parameterized by rank-width}
\newcommand{\paperhead}[2]{%
  \begin{center}
  \vspace*{3mm}
  {\fontsize{20}{24}\selectfont\bfseries\color{ink}#1\par}
  \vspace{3mm}
  {#2\par}
  \end{center}
  \thispagestyle{plain}}
\setlist{itemsep=2.2pt,topsep=5pt,parsep=1pt,leftmargin=1.8em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{ink!45}\leaders\hrule height\headrulewidth\hfill}}
\newcommand{\overview}[1]{\par\medskip\noindent\textbf{\color{ink}#1}\enspace\ignorespaces}

\usepackage[all,defaultlines=3]{nowidow}
\newcommand{\cost}{2^{O(k^2)}n^{O(1)}}
\author{Sebastian Siebertz}
\hypersetup{pdfauthor={Sebastian Siebertz}}
\begin{document}
\paperhead{Graph canonization\\parameterized by rank-width}
  {\color{black}{\large Sebastian Siebertz\par}
   \vspace{1mm}
   {\small University of Bremen\par}
   \href{mailto:siebertz@uni-bremen.de}{\color{black}\small\texttt{siebertz@uni-bremen.de}}\par
   {\small\href{https://doi.org/10.5281/zenodo.25768006}{doi:10.5281/zenodo.25768006}}}

\begin{abstract}
  \noindent
We prove that graph canonization is fixed-parameter tractable when parameterized by rank-width.
More precisely, given a vertex-colored graph on~$n$ vertices of rank-width~$k$, we compute a canonical copy of the graph and all isomorphisms to this copy in time~$\cost$.
\end{abstract}

\section{Introduction}

How can we put the vertices of a graph in an order that depends only on the graph?
Of course, if two vertices can be interchanged by an automorphism, we cannot hope to say which of the two should come first.
We may, however, ask that we always obtain the same adjacency matrix, no matter in which order the vertices were given to us.
This is the \emph{graph canonization problem}.

How can we compute a canonical form of a graph?
A natural idea is to proceed recursively.
We divide the vertex set into two smaller parts, compute a canonical form of each of the two induced subgraphs, and then put the two graphs together again.
Of course, we also have to remember how the vertices of the two parts are connected to each other.
And how should we choose the partition in the first place?
Ideally, we would like to choose it in such a way that every isomorphism between two graphs maps the partition of the first graph to the partition of the second.

Let us consider a star with at least three leaves, all of the same color.
We can easily separate the center from the leaves.
But how should we continue with the set of leaves?
Every permutation of the leaves is an automorphism of the star.
Hence there is no way to divide them into two nonempty parts in an isomorphism-invariant way.
There is, however, a very natural partition into more than two parts.
We simply put each leaf into a part of its own.

In general, how can we find such a partition and then put the parts together efficiently?
A rank decomposition tells us how to divide a graph into smaller and smaller parts, so that the adjacency between each part and the rest of the graph is given by a matrix of small rank.
For many algorithmic applications we may start with any such decomposition.
For canonization, however, we have to explain why two different decompositions of the very same graph lead to the same answer.

For every fixed rank-width we have known for some time how to canonize graphs in polynomial time.
For instance, the algorithm of Grohe and Neuen~\cite{gn} takes time~\mbox{$O(n^{3k+7}\log n)$} on graphs with~$n$ vertices and rank-width at most~$k$.
It remained open whether we can canonize graphs of rank-width~$k$ in fixed-parameter time, that is, in time~\mbox{$f(k)n^{O(1)}$} for some computable function~$f$.

Until very recently, this question was open even for testing whether two given graphs are isomorphic~\cite{gn,neuen}.
The first version of a preprint contributed by Curticapean~\cite{hex} gave a fixed-parameter algorithm for finding all isomorphisms between two graphs.
The second version, which appeared shortly afterwards, improved the dependence on the rank-width from~\mbox{$2^{O(k^2)}$} to~\mbox{$2^{O(k\log k)}$}~\cite{hex2}.

The question whether we can also canonize graphs in fixed-parameter time remained open~\cite{hex}.
In this paper we answer this question in the affirmative.

\subsection{Our result}

All graphs considered in this paper are finite, simple and undirected.
Isomorphisms must preserve vertex colors.
For the running times we assume that the colors of a graph on~$n$ vertices belong to~$[n]=\{1,\ldots,n\}$.
If the colors are strings, we can first number the distinct strings in lexicographic order and restore their names in the canonical copy.

A \emph{canonical form} assigns to every graph~$G$ on~$n$ vertices an isomorphic copy~$\operatorname{can}(G)$ on~$[n]$ so that isomorphic graphs are assigned identical copies, including the colors.
We call an isomorphism from~$G$ to this copy a \emph{labeling} of~$G$.
Given any one such labeling~$\pi$, all the others are obtained by first applying an automorphism of~$G$ and then applying~$\pi$.
Hence we can describe all labelings by giving the map~$\pi$ and a set of generators of~$\Aut(G)$.

Let~$M$ be the adjacency matrix of a graph~$G$ with vertex set~$V$.
For a set~$X\subseteq V$, the \emph{cut rank} of~$X$ is
\[
             \rho(X)=\rk_{\F} M[X,V\setminus X].
\]

All ranks and vector spaces in what follows are over the field~$\F$ with two elements.
A \emph{rank decomposition} of~$G$ is a tree of maximum degree three whose leaves are in one-to-one correspondence with the vertices of~$G$.
Each edge of the tree gives a partition of the leaves into two sets.
The width of the decomposition is the largest cut rank of such a set, and the \emph{rank-width}~$\rw(G)$ is the least width of a rank decomposition of~$G$.
The graphs of rank-width zero are precisely the edgeless graphs.

We can now state our main result.
The same algorithm works for every rank-width~$k$, and the degree of the polynomial in~$n$ is independent of~$k$.
We do not need a rank decomposition as part of the input.

\begin{theorem}\label{main}
There is a deterministic algorithm that, given a vertex-colored graph~$G$ on~$n$ vertices of rank-width~$k$, computes a canonical form of~$G$ and all isomorphisms from~$G$ to this form in time~\mbox{$\cost$}.
\end{theorem}

Rank-width is closely related to clique-width.
Oum and Seymour~\cite{os} proved that for every nonempty graph~$G$ we have
\[
          \rw(G)\ \le\ \cw(G)\ \le\ 2^{\rw(G)+1}-1.
\]

Thus the same classes of graphs have bounded rank-width and bounded clique-width.
For the following consequence we use the first inequality.

\begin{corollary}\label{cor:cw}
Given a vertex-colored graph~$G$ on~$n$ vertices of clique-width~$c$, we can compute a canonical form of~$G$ and all isomorphisms from~$G$ to this form in time~\mbox{$2^{O(c^2)}n^{O(1)}$}, without a clique-width expression.
\end{corollary}

For instance, on graphs of rank-width at most~$\sqrt{\log n}$ the algorithm runs in polynomial time.
We shall see that the quadratic exponent in the parameter comes up rather naturally.
When the cut rank is~$k$, a change of basis at the cut is described by a binary matrix with just~$k^2$ entries.

\subsection{Related work}

Once we can canonize graphs, we can test two graphs for isomorphism simply by comparing their canonical forms.
The question of how to pass in the other direction, from isomorphism testing to canonization, has a long history going back to the work of Babai and Luks~\cite{bl}.
Babai gave a quasipolynomial time algorithm for graph isomorphism~\cite{babai} and subsequently described how to extend his approach to canonization~\cite{canon}.
For isomorphism testing on general graphs, Hajiaghayi and JafariRaviz~\cite{hj} reported a running time of~\mbox{$n^{O(\log n)}$}.
Two recent preprints, by Chen and Li~\cite{cl} and by Hajiaghayi and JafariRaviz~\cite{hj2}, report a running time of~\mbox{$n^{o(\log n)}$}.
For a general approach to canonizing combinatorial objects, including objects built from permutation groups, we refer to Schweitzer and Wiebking~\cite{sw}.

It is instructive to compare the situation for rank-width with that for treewidth.
For graphs of bounded treewidth, Lokshtanov, Pilipczuk, Pilipczuk and Saurabh~\cite{lpps} gave the first fixed-parameter algorithm for isomorphism testing and, in fact, also for canonization.
For graphs of treewidth~$t$, Grohe, Neuen, Schweitzer and Wiebking~\cite{gnsw} improved the running time for canonization to~\mbox{$2^{O(t^2\log t)}n^{O(1)}$}.
Here we can also apply Theorem~\ref{main} directly.
Indeed, as the rank-width is at most~$t+1$ by a result of Oum~\cite{oum}, we obtain a running time of~\mbox{$2^{O(t^2)}n^{O(1)}$}.
For other aspects of this problem we refer to the logspace canonization algorithm of Elberfeld and Schweitzer~\cite{es}, the isomorphism algorithm of Wiebking~\cite{wiebking}, and the survey of Neuen~\cite{neuen}.

One way of going beyond bounded treewidth is to exclude a fixed graph~$H$ as a minor.
Lokshtanov, Pilipczuk, Pilipczuk and Saurabh~\cite{minor} gave a canonization algorithm for these graphs with running time~\mbox{$f(H)n^{O(1)}$}.
For graphs excluding a subdivision of~$K_h$, recent preprints report a running time of~\mbox{$n^{O(\log h)}$} for canonization~\cite{ganz} and of~\mbox{$2^{O(\log^2 h)}n^{O(1)}$} for isomorphism testing~\cite{ycz}.

Bounded rank-width allows for quite different graphs.
For example, every complete graph on at least two vertices has rank-width one, whereas its treewidth is one less than its number of vertices.

Oum and Seymour~\cite{os} introduced rank-width in their work on approximating clique-width.
The problem of finding a decomposition of small width has since been studied extensively.
Courcelle and Oum~\cite{co} established fixed-parameter tractability for rank-width.
For algorithms constructing decompositions see, in particular, Hlin\v{e}n\'y and Oum~\cite{ho}, Jeong, Kim and Oum~\cite{jko}, and the almost-linear time algorithm of Korhonen and Soko{\l}owski~\cite{ks}.
Kwon~\cite{kwon} recently gave a fixed-parameter factor-two approximation for clique-width itself.
For our purposes a particularly useful result is the algorithm of Korhonen and Oum~\cite{ko} for branch-width of connectivity functions.
Applied to the cut-rank function, it gives us an optimal rank decomposition within the time bound of Theorem~\ref{main}.

A different approach to constructing decompositions comes from logic.
In a recent paper~\cite[Theorem~1.1]{siebertz} we showed that for every fixed~$k$ there is a transduction in monadic second-order logic that maps every graph of clique-width at most~$k$ to at least one clique expression of width bounded in terms of~$k$.
One may wonder whether this already gives a canonization algorithm.
The difficulty is that different choices of the parameters of the transduction may give very different clique expressions for the same graph.
While the family of all these expressions is isomorphism-invariant, it is not clear how to choose one of them canonically in fixed-parameter time.

Das, Enduri and Reddy~\cite{der} gave a polynomial time isomorphism test for graphs of clique-width at most three.
The first polynomial time test for every fixed rank-width is due to Grohe and Schweitzer~\cite{gs-rank}.
Their algorithm makes use of a canonical treelike decomposition.
An important ingredient is their work on computing with tangles~\cite{gs-tangle}, a concept introduced by Robertson and Seymour~\cite{rs} in the Graph Minors series.
Grohe and Neuen~\cite{gn} then showed that the~$(3k+4)$-dimensional Weisfeiler--Leman algorithm identifies every graph of rank-width at most~$k$.
This is how they obtained the canonization algorithm mentioned above.
Levet, Rombach and Sieger~\cite{lrs} showed that for fixed rank-width canonization can even be carried out in the parallel complexity class~$\mathrm{TC}^2$.
A recent preprint of Kalampakas~\cite{kal} improves the bound on the Weisfeiler--Leman dimension to~$3k+1$ for~$k\ge 1$.

\overview{Isomorphism and canonization for rank-width.}
Let us return to the question of Grohe and Neuen~\cite[Section~6]{gn} and Neuen~\cite[Question~6.2]{neuen} about fixed-parameter tractability of isomorphism testing.
Given two vertex-colored graphs on~$n$ vertices each, let~$r$ be the smaller of their rank-widths.
Theorem~1.1 of~\cite{hex} gives a running time of~\mbox{$2^{r^{O(1)}}n^{O(1)}$} for finding all isomorphisms between them.
With the string isomorphism bound of Hajiaghayi and JafariRaviz~\cite[Proposition~7.2]{hj}, this becomes~\mbox{$2^{O(r^2)}n^{O(1)}$}.
The second version of the preprint~\cite{hex2} reports a faster algorithm that finds all isomorphisms between the two graphs and counts them in time~\mbox{$2^{O(r\log r)}n^{O(1)}$}.
Theorem~\ref{main} gives the quadratic exponent for the stronger task of canonization.

Let us see why this also gives all isomorphisms in time~\mbox{$2^{O(r^2)}n^{O(1)}$} even when the two rank-widths are very different.
We try the widths~$1,2,\ldots$ on both graphs and stop as soon as one of them passes the width test.
If the other graph fails at this width, the graphs cannot be isomorphic.
Otherwise we may canonize both within the claimed time bound.
If their canonical forms agree, we compose a labeling of the first graph with the inverse of a labeling of the second.
Together with the generators for the first graph, this describes all isomorphisms.

\section{An outline of the proof}\label{sec:overview}

Before giving the details, let us see how one might try to use a rank decomposition for canonization.
We shall start at the leaves, where there is very little to do, and ask what we would like to know when we come to an inner node.
This will also explain why we have to take some care in choosing the pieces on which we recurse.

\overview{What do we have to remember about a piece?}
Let~$X$ be one side of a cut.
Two vertices of~$X$ with the same neighbors outside~$X$ can be treated alike when we insert the edges to the rest of the graph.
We call each class of vertices with the same exterior neighborhood a \emph{port} of~$X$.
We would like to number the vertices of~$G[X]$ and record at every vertex the name of its port.
If we have done this for the two children of a node, we can read off which pairs of ports to join, put the two numbered graphs next to one another and insert all missing edges between them.
The order of the two children is of little concern, as we can simply try both orders and take the smaller answer.

The difficulty is that we do not have names for the ports.
For example, we cannot use the first vertex outside~$X$ to tell two ports apart, as the first vertex might be a different one in a second copy of our graph.
Here we may use the fact that the ports are rows of a matrix.
If the rank is~$b$, we choose a basis among these rows and give every row its coordinates in this basis.
Since there are at most~$2^b$ distinct rows, we can try all ordered bases in at most~$2^{b^2}$ ways.
We keep one numbered copy for each basis.
An isomorphism takes bases to bases and preserves coordinates.

The idea of giving names to the distinct rows of a cut matrix is also used in the isomorphism algorithm of~\cite{hex}.
Where the two approaches differ is in how long we need to remember these names.
In~\cite{hex} we may still have to compare names introduced at several earlier cuts.
In our approach, once we have computed the table of a piece, we can forget all names except those of its ports.
To keep the tables small, we therefore have to control the dimension of the space spanned by the ports of each piece throughout the recursion.

\overview{Why do we need to look outside?}
Suppose that, whenever we divide a piece into two parts, the matrix between the two parts has rank one.
How many ports can a piece have after several such divisions?
Consider the matching in Figure~\ref{fig:matching}.
We can remove the vertices on the right one at a time, and at each step there is only one edge to the vertex we remove.
In the end, however, every vertex on the left has a different neighbor outside, and the corresponding rows are even linearly independent.
Thus we cannot bound the size of the table from the ranks between siblings alone.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small,text=ink},
    dot/.style={circle,draw=ink,thick,fill=white,inner sep=2pt}]
  \foreach \s in {0,1,2}{
    \begin{scope}[xshift=\s*4.85cm]
       \ifcase\s
         \filldraw[fill=pale,draw=teal,rounded corners=5pt] (-.78,-.31) rectangle (2.24,2.1);
         \node[font=\small\sffamily] at (.73,-.71) {Before the first cut};
       \or
         \filldraw[fill=pale,draw=teal,rounded corners=5pt]
          (-.78,-.31) -- (2.24,-.31) -- (2.24, .9) -- (.73,.9)
          -- (.73,2.1) -- (-.78,2.1) -- cycle;
         \node[font=\small\sffamily] at (.73,-.71) {After two cuts};
       \or
         \filldraw[fill=pale,draw=teal,rounded corners=5pt] (-.78,-.31) rectangle (.73,2.1);
         \node[font=\small\sffamily] at (.73,-.71) {After four cuts};
       \fi
       \foreach \i in {1,2,3,4}{
          \pgfmathsetmacro{\y}{.6*(4-\i)}
          \ifnum\i>\numexpr2*\s\relax
             \draw[ink,semithick] (0,\y)--(1.46,\y);
          \else
             \draw[rust,thick,densely dashed] (0,\y)--(1.46,\y);
          \fi
          \node[dot,fill=teal] at (0,\y) {};
          \node[dot] at (1.46,\y) {};
          \node[anchor=east] at (-.06,\y) {$a_{\i}$};
          \node[anchor=west] at (1.52,\y) {$b_{\i}$};
       }
    \end{scope}
  }
\end{tikzpicture}
\caption{At each step we remove just one vertex~$b_i$ from the shaded piece.
The dashed edges go to vertices removed earlier.
With~$m$ edges in the matching the last cut matrix is the identity matrix of order~$m$, although each individual split has rank one inside the piece being split.}
\label{fig:matching}
\end{figure}

\overview{Keeping the cut rank small.}
Our first idea is to replace the outside of a piece by a few vertices, which we call markers.
If the cut rank is~$b$, we need only~$b$ markers, one for each of a basis of the rows as seen \emph{from the outside}.
We prescribe on which side of a cut each marker must lie, and find a cut of minimum rank with this property.
What is useful about such a cut is that if we apply it to any subset of our piece, the cut rank of neither of the two parts can exceed that of the subset.
This follows from the two submodularity inequalities for the cut-rank function.

We try all choices for the markers and their two sides.
Once~$b>3k$, at least one of the resulting cuts brings down the rank on both sides.
To see this we look at an edge of a rank decomposition that divides the markers as evenly as possible.
This is a typical use of the given tree in our proof.
It tells us that a good cut is present among the cuts we have computed.
We need never decide which of them it is.

\overview{Making the same recursive calls.}
Suppose now that we have a family of cuts, each of small rank, and that we have several ways of ordering them.
We would like to apply all cuts, one after the other, using the markers to bring down the cut rank whenever necessary.
If we do this in two different orders, the marker cuts may be different, and so may the final pieces.
Making a fresh recursive call for every piece in every order could multiply the running time by a function of~$k$ at each level.

Here a simple observation helps.
Once we have finished with the first order, we can repeat the entire construction for the second order on the pieces we already have.
Each original cut has already been made, so only marker cuts can still divide a piece.
And we have just seen that a marker cut works on every subset of the piece on which we found it.
Hence we can take the common refinement for all orders, without any further increase in the cut rank.
We now have just one collection of recursive calls.

\overview{Many children.}
There is a second way in which we may arrive at a large family of pieces.
As in the example of the star, these pieces may have no natural order at all.
In our application, whenever this happens, the matrix between any union of children and the remaining children has small rank.
This allows us to find a small number of vertices whose adjacencies tell us how to join all the children.
We call these vertices \emph{probes}.
The idea is to choose a largest nonsingular submatrix between two unions of children and use its rows and columns to recover the other entries.
Some pairs of children on the same side still need attention, but a second choice of probes suffices.
We show in Section~\ref{sec:states} how to search for the probes without trying all tuples of vertices.

\overview{Where do we find the cuts?}
So far we have described how we deal with a family of cuts once we have found it.
To find the cuts, we use the notion of a tangle.
Informally, a tangle points to a highly connected part of the graph by choosing, for every cut of small order, the side on which this part lies.
We call the other side small.
If two tangles disagree on a cut, we can use this disagreement to separate them.
Following Grohe and Schweitzer~\cite{gs-tangle,gs-rank} and~\cite{hex}, we do this until we are left with at most one tangle at each order under consideration.
We now treat each set of vertices we have already processed as a single unit, which we call an atom.
Here we build on the decomposition in Sections~4--6 of~\cite{hex}.
In particular, we use the distinction between active and passive atoms, the short descriptions of tangles and the method for counting cuts.
We give the details because we change both the way we choose the cuts and the way we put the pieces together.

Once there is at most one tangle at each order, we first consider sets~$X$ for which a balanced cut is easy to find.
We call them suitable sets.
For example, every subset of a small side is suitable.
The property we need is that, if~$X$ has enough atoms, some proper subset containing at least a sixth of them has cut rank at most that of~$X$.
To turn this existence statement into a choice respected by isomorphisms, we use the space spanned by the ports of~$X$.
For each hyperplane we look for a large set of small cut rank whose ports lie in that hyperplane.
A basis orders the hyperplanes, so we can use our common refinement argument.
If this search gives us nothing, two distinct largest proper subsets of the desired rank either cover~$X$ or have very small intersection.
We shall see that we are then left with at most six choices, or with precisely the kind of partition into many children that we can handle by probes.

\overview{Getting started.}
It remains to get to suitable sets in the first place.
Here we have some freedom, since we have to do this only once after the tangles have stopped distinguishing parts of the graph.
The key is to give the atoms weights in such a way that every two small sides together miss an appreciable amount of weight.
We can do this by repeatedly increasing the weights of atoms that are often missed by the best pairs.
We use all pairs that tie for the optimum, so that the resulting distribution is invariant.

After removing two or three small sides, either all pieces are suitable or we are left with a piece on which every small side has very little weight.
In the latter case we use the distance argument of~\cite{hex}.
We choose a balanced cut of small rank uniformly at random and take the distance between two atoms to be the probability that the cut separates them.
We can compute this probability exactly.
A ball of appreciable weight gives a useful cut.
If all balls of a certain radius have very little weight, we use the argument of~\cite[Lemma~6.3]{hex} to predict the adjacencies of distant vertices from a small table.
Subtracting these predicted entries leaves small components, many of which we can put together by our procedure for many children.

\overview{From the tables to the answer.}
At the very end there is no vertex outside our piece.
All ports have the same empty name, so we are left with just one numbered graph.
We can now also find a map to this graph.
For instance, to test whether a vertex can be given the number one, we give this vertex a new color in the input and give vertex one the same new color in the numbered graph.
We canonize both colored graphs again and compare the answers.
In this way we can prescribe more and more images, and the same idea gives generators of the automorphism group.

It is worth pointing out where we can afford to repeat work.
Within a suitable set all choices of an order give the same recursive calls.
We are free to try several ways of reaching the suitable sets, since we do this just once in a terminal problem.
And once we have computed the table of a set that we contract to an atom, we use the very same table throughout the rest of the computation.

\overview{Organization of the paper.}
Section~\ref{sec:states} explains how to construct the numbered copies.
Sections~\ref{sec:hierarchy} and~\ref{sec:refinement} describe the recursion on tangles and introduce the markers.
Section~\ref{sec:suitable} contains the recursion on suitable sets, and Sections~\ref{sec:initial} and~\ref{sec:metric} explain how to reach these sets.
We put the arguments together and obtain the labelings in Section~\ref{sec:assembly}.
To keep the proof self-contained we give the algorithms for finding and counting cuts, listing tangles and computing a rank decomposition in Appendix~\ref{sec:queries}.

\overview{Conventions.}
We call a family of objects \emph{equivariant} if every isomorphism of the input graphs maps one family onto the other.
In particular, on a single graph the family is preserved by every automorphism.
An individual member need not be fixed.
When taking the least of several numbered graphs or records we use a fixed unambiguous encoding and compare strings lexicographically.
We shall use the word \emph{order} of a set for its cut rank.

For an edgeless graph we simply number the vertices in order of their colors.
The transpositions of vertices of the same color generate the full automorphism group.
We may therefore assume from now on that the input graph~$G$ has an edge, so that its rank-width~$k$ is at least one.

\section{How to put the pieces together}\label{sec:states}

Suppose that we have already numbered the vertices of two disjoint pieces~$Y$ and~$Z$ of our graph.
What information do we need to put the two numbered graphs together?
If we replace a vertex in~$Y$ by another vertex of the same port, its neighbors in~$Z$ stay the same.
The same holds with the roles of~$Y$ and~$Z$ interchanged.
Hence between a port of~$Y$ and a port of~$Z$ we have either all edges or no edges.
It therefore suffices to give each vertex the name of its port.
Let us first see how to choose these names.

\paragraph{Naming the ports.}
Consider a piece~$X$ of order~$q=\rho(X)$.
We identify each port with its row in~$M[X,V\setminus X]$.
These rows span a space of dimension~$q$, the \emph{port space} of~$X$.
We choose an ordered basis~$\xi$ from the distinct rows and use the coordinates of a port in this basis as its name.
We call this binary word of length~$q$ the~\emph{$\xi$-word} of the port.
An isomorphism permutes the columns of the matrix and hence preserves all linear relations among its rows.
In particular, if we carry the basis along with the isomorphism, the words stay the same.

We can afford to try all these bases.
Indeed, each of the~$q$ basis vectors can be chosen in at most~$2^q$ ways.
We keep a table for~$X$ with one entry for each basis, hence at most~$2^{q^2}$ entries.
The entry for~$\xi$ is a copy of~$G[X]$ on~$[|X|]$ in which each vertex carries its color and the~$\xi$-word of its port.
Even when two copies are equal, we keep both indices, since the basis tells us which actual port each word names.

We require the following invariant.
Whenever an isomorphism of the input graphs takes one occurrence of~$X$ in our construction to another, together with all its specified parameters, the entries for corresponding bases are equal.
We ask for this only for isomorphisms of the whole inputs.
At the root, where~$X=V$, the unique basis is empty, and deleting the empty words gives us a canonical copy of~$G$.

\paragraph{Joining two children.}
The table of a singleton is immediate.
Suppose now that~$Y$ and~$Z$ partition~$X$ and that we have computed their tables.
Fix a basis for~$X$.
We try both orders of the children and all pairs of entries from their tables.
For each pair we put the two numbered copies one after the other and insert the edges between them, using the ports as described above.
By restricting a child row to~$V\setminus X$ we also find its parent port, so we can replace every child word by the appropriate parent word.
Each result is a copy of~$G[X]$, and the least result satisfies our invariant.
The same rule works for any fixed number of children.

Often we will have several ways of splitting~$X$, possibly depending on its basis.
We may use any nonempty equivariant family of such choices and take the least result for the given basis.
A choice can itself be a tree of successive binary splits.
If several trees end at the same pieces with the same rules for the remaining computation, we compute the tables of these pieces just once.
At each step we pass on only numbered graphs with port words, so the size of an entry is independent of the depth of the tree.

\subsection{Joining many children}

If there are no edges between the children, we can simply choose a least copy of each child with the parent words and sort these copies.
We would like to do much the same when there are edges between the children.
We shall see that this is possible if every cut obtained by putting whole children on either side has small rank inside~$X$.
We call such a partition a \emph{split with bounded unions}.

\begin{lemma}\label{lem:rwportminor}
Let the children form a partition of~$X$, and suppose that
\[
  \rk M[I,X\setminus I]\le b
  \qquad\text{for every union~$I$ of children.}
\]
Fix the parent port words.
For each child let us be given a nonempty family of numbered copies displaying its ports.
Suppose that isomorphisms carry each family to the corresponding family under the induced maps on ports.
Let~$L$ be the total size of the supplied copies.
Then we can compute an invariant numbered copy of~$G[X]$ with the parent port words in time~\mbox{$2^{O(b^2)}(n+L)^{O(1)}$}.
\end{lemma}

\begin{proof}
Our idea is to select a few vertices, which we call \emph{probes}, and to record for each vertex its adjacencies to the probes in other children.
We shall need at most~$6b$ probes to recover all edges between children.
Once we have these records, we can again sort the copies.
The second part of the proof explains how to find the probes without trying all tuples of vertices.

\paragraph{The first probes.}
Take two ordered lists~$\alpha,\beta$ of vertices of~$X$ of the same length~$d$.
We require that no child meets both lists and that~$C=M[\alpha,\beta]$ is invertible.
Let~$A$ be the union of the children meeting~$\alpha$ and let~$B$ be the union of those meeting~$\beta$.
Choose~$d$ as large as possible.
This maximum is exactly the largest rank of a cut between unions of children.
Indeed, every such minor lies in a cut matrix, and every cut matrix contains an invertible minor of its rank.
In particular we have~$d\le b$.

Let~$x,y$ belong to different children, with~$x\notin B$ and~$y\notin A$.
Appending~$x$ to~$\alpha$ and~$y$ to~$\beta$ still leaves the two lists in disjoint families of children.
By maximality of~$d$ the enlarged matrix is singular, so
\begin{equation}\label{eq:rwportdecode}
  M[x,y]=M[x,\beta]\,C^{-1}M[\alpha,y].
\end{equation}
Indeed, subtracting the linear combination of the first~$d$ rows with coefficients~$M[x,\beta]C^{-1}$ from the last row leaves zeros in the first~$d$ positions.
The last entry must then be zero as well.
We may also interchange~$x$ and~$y$.
Thus the only pairs of different children still to consider are those both in~$A$ or both in~$B$.
If~$d=0$, all entries between children are zero and we need no probes.

\paragraph{The additional probes.}
Fix a child~$D$ in~$A$.
To read the entries between~$D$ and the other children in~$A$, we use the rectangle
\[
                 R_D=M[A\setminus D,B\cup D].
\]
Its rows and columns lie on opposite sides of the cut at~$A\setminus D$, so its rank is at most~$d$.
The key observation is that we can reuse every row of~$\alpha$ outside~$D$.
Indeed, if~$e_D$ positions of~$\alpha$ lie in~$D$, the remaining~$d-e_D$ rows are independent on~$\beta$.
We take the lexicographically first subsequence of~$d-e_D$ column positions of~$\beta$ giving an invertible minor on these rows.

We extend this minor within~$R_D$ until its size is the rank of~$R_D$.
Indeed, if the minor is still too small, some entry of~$R_D$ must fail the identity~\eqref{eq:rwportdecode} for this minor.
Otherwise the entire rectangle would factor through the minor.
We can therefore add the row and column of this entry, keeping the minor invertible.
We need at most~$e_D$ new rows and as many new columns, since~$\rk R_D\le d$.

We do this for every child in~$A$ and, with the two lists interchanged, for every child in~$B$.
Each of the first~$2d$ positions belongs to just one child.
Hence the number of probe positions we need is at most
\[
                       2d+2\sum_D e_D=6d .
\]
This tells us how to choose probes if we are given the first minor.
We next explain how to recognize a good choice using only the entries between probes.

\paragraph{An example.}
Figure~\ref{fig:probes} shows why we may need the second step.
Let us take four children and the following five edges between them, where we write~$ij$ for the edge joining~$i$ and~$j$.
\[
 P=\{0,1\}, \quad Q=\{2,3\}, \quad R=\{4\}, \quad S=\{5\},
 \qquad 03,05,12,14,35.
\]
The lists~\mbox{$\alpha=(0,1)$} and~\mbox{$\beta=(2,5)$} give an invertible minor.
Only the two cuts with three vertices on each side could have rank larger than two.
On the side~$P\cup R$ row~$4$ is zero, and on~$P\cup S$ rows~$0$ and~$5$ agree.
Hence~$d=2$.
In~$R_S$ we keep row~$2$ and column~$1$.
Using this minor alone in~\eqref{eq:rwportdecode} would give zero at~$(3,5)$, where the actual entry is one.
Adding row~$3$ and column~$0$ gives an invertible minor of rank~two.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=6.4mm,y=-5.4mm,
  every node/.style={inner sep=0pt,text=ink,font=\small},
  heading/.style={font=\small\sffamily\bfseries},
  index/.style={font=\footnotesize,text=ink!80},
  first/.style={draw=teal,line width=1.2pt},
  extra/.style={draw=rust,line width=1.1pt}]
  \node[heading] at (3,-1.65) {The first minor $C$};
  \fill[ink!8] (0,0) rectangle (2,2) (2,2) rectangle (4,4)
               (4,4) rectangle (5,5) (5,5) rectangle (6,6);
  \fill[teal!16] (3,0) rectangle (5,2);
  \fill[rust!13] (2,4) rectangle (4,5) (4,2) rectangle (5,4);
  \draw[ink!30,thin] (0,0) grid[xstep=6.4mm,ystep=5.4mm] (6,6);
  \draw[ink!75] (0,0) rectangle (6,6);
  \foreach \i in {2,4,5}{
    \draw[ink!75] (\i,0) -- (\i,6) (0,\i) -- (6,\i);
  }
  \foreach \i/\v in {0/0,1/1,2/3,3/2,4/5,5/4}{
    \node[index] at (\i+.5,-.5) {$\v$};
    \node[index] at (-.5,\i+.5) {$\v$};
  }
  \foreach \j/\partname in {1/P,3/Q,4.5/S,5.5/R}{
    \node at (-1.35,\j) {$\partname$};
  }
  \foreach \row [count=\i from 0] in {
    {{},{},1,0,1,0},
    {{},{},0,1,0,1},
    {1,0,{},{},\textcolor{rust}{?},0},
    {0,1,{},{},\textcolor{rust}{?},0},
    {1,0,\textcolor{rust}{?},\textcolor{rust}{?},{},0},
    {0,1,0,0,0,{}}}{
    \foreach \bit [count=\j from 0] in \row {
      \node at (\j+.5,\i+.5) {$\bit$};
    }
  }
  \draw[first] (3,0) rectangle (5,2);
  \draw[-{Stealth[length=2.1mm]},ink!80,line width=.65pt]
    (6.7,3) -- (11.4,3)
    node[midway,above=4pt,index] {rows $2,3$}
    node[midway,below=4pt,index] {columns $1,0,5$};
  \node[heading] at (14.5,-1.65) {The rectangle $R_S$};
  \begin{scope}[shift={(12.4,1)},x=8.96mm,y=-7.56mm]
    \fill[teal!16] (0,0) rectangle (1,1);
    \fill[rust!13] (2,0) rectangle (3,2);
    \draw[ink!75] (0,0) rectangle (3,2)
      (1,0) -- (1,2) (2,0) -- (2,2) (0,1) -- (3,1);
    \foreach \i/\v in {0/1,1/0,2/5}{
      \node[index] at (\i+.5,-.4) {$\v$};
    }
    \foreach \i/\v in {0/2,1/3}{
      \node[index] at (-.36,\i+.5) {$\v$};
    }
    \foreach \i/\j/\v in {0/0/1,1/0/0,2/0/0,0/1/0,1/1/1,2/1/1}{
      \node at (\i+.5,\j+.5) {$\v$};
    }
    \draw[extra] (0,0) rectangle (2,2);
    \draw[first] (.06,.06) rectangle (.94,.94);
  \end{scope}
  \node[font=\footnotesize,text=teal] at (14.5,4.85)
    {Keep row $2$ and column $1$.};
  \node[font=\footnotesize,text=rust] at (14.5,5.75)
    {Add row $3$ and column $0$.};
\end{tikzpicture}
\caption{The blank squares belong to single children.
The first minor gives all entries between children except those marked with a question mark.
The extended minor in~$R_S$ gives these entries and their transposes.}
\label{fig:probes}
\end{figure}

\paragraph{What we record.}
We use exactly~$6d$ positions, all in children meeting the first minor.
We may repeat a vertex, so we can fill any spare positions when~$d>0$.
We record which positions give the two ordered lists~$\alpha$ and~$\beta$.
We also record which probes belong to the same child.
To do so, we give the children in~$A\cup B$ distinct positive numbers, called \emph{roles}, and try all numberings.
We also allow positive roles without probes.
We use at most~$2b$ positive roles and assign each to a different child.
Other children have role~zero.
Our common table records~$d$, the number of roles, both lists of positions, the role at each position and all entries between probes in distinct children.
We put zero in the remaining entries.

For each child~$D$ meeting the first minor we can now read the part of~$R_D$ on the probe positions.
Let~$r_D$ be its rank.
Among all choices with maximum~$d$ we maximize~$\sum_D r_D$.
Why does this work even though we are free to choose the first minor?
Fix the first minor of a winning choice for a moment.
For every~$D$ we have~$r_D\le\rk R_D$.
The extension argument above shows that with this very first minor we can attain equality for all~$D$ at once.
Repeating a row or column does not change a rank.
Thus every winning choice attains all these equalities.

Each vertex receives a record consisting of its parent word and its adjacencies to the probes, with a blank at every position in its own child.
Within each child this record depends only on the port.
We can therefore replace the port names in any supplied copy by these records.
The blanks tell us whether the vertex belongs to~$A$ or~$B$ and, if so, which probes are in its child.
For example, to read an entry between two children in~$A$, let the second vertex belong to~$D$.
We take a full rank minor in the stored part of~$R_D$ and apply~\eqref{eq:rwportdecode}.
All its columns lie outside the first child's vertex set, and all its rows lie outside~$D$.
Hence we never have to read a blank.
The other cases follow by symmetry or use the first minor.

For fixed probes we choose the least resulting copy of each child and sort these copies.
Our aim is to minimize the pair consisting of the common table and this sorted sequence, subject to the two maximizations above.
From the pair we can recover a numbered copy of~$G[X]$ by joining the child copies in the given order, filling in the entries between them and keeping only the colors and parent words on the vertices.

\paragraph{How to find the probes.}
We first give the vertices a small number of temporary types such that the types of any two vertices in different children determine their adjacency.
For this purpose we start with two empty lists and greedily add a row and a column whenever this keeps the minor invertible and the two lists in disjoint families of children.
The lists may be shorter than~$d$, but~\eqref{eq:rwportdecode} still holds between any two distinct children missed by both lists, since otherwise we could extend the minor.

Let~$T$ be the union of the children met by these greedy lists.
For a vertex outside~$T$ we use its row towards~$T$ as its type.
This gives at most~$2^b$ types and includes all bits towards the two lists.
For a vertex in~$T$ we use its child and its row towards all the other children.
There are at most~$2b$ such children and at most~$2^b$ rows for each.
Thus we have at most~$(2b+1)2^b$ types altogether.
They determine the entries between children directly if one vertex lies in~$T$, and by the formula otherwise.
We build a table of the entries for all pairs of types that occur in distinct children by scanning the matrix.

We try every~$d\le b$, every number of positive roles up to~$2b$, both lists of positions, and the role and temporary type at each position.
We require that no role occurs in both lists and that each role used by a probe occurs in one of them.
With~$6d$ positions this gives~$2^{O(b^2)}$ choices.
The table of type pairs gives all entries of the common table.
We discard a choice if a required entry is missing or the first minor is singular.
We can now read all the ranks~$r_D$.

\paragraph{Assigning the roles.}
For each child we consider role~zero and each nonzero role for which it contains all the required types.
Once we give the child a role, we know which positions in its vertex records are blank.
The table of type pairs gives all the other bits towards the probes.
We discard this option if any required bit is missing or if the records fail to agree on a port.
For each remaining option we find the least copy of this child with these records.

We have to use each nonzero role exactly once.
We scan the children in any order and keep, for every subset of nonzero roles already used, the least sorted sequence of copies obtained so far.
At the next child we may use role~zero or any unused role allowed for it, and we insert its copy in sorted order.
Indeed, the options for the remaining children depend only on the subset of roles already used.
Moreover, the lexicographic order of two sorted sequences of equal length is preserved when we insert the same further entries into both.
This gives the least sequence using each nonzero role once in time~$2^{O(b)}(n+L)^{O(1)}$ for each choice.

Every assignment found in this way can be realized.
At each probe position we simply choose any vertex of the required type in the child with the given role.
We may choose these vertices independently since repetitions are allowed and the types fix all entries between different children.
Conversely, every actual choice of probes occurs in our search.

We can now maximize first~$d$ and then~$\sum_D r_D$, and finally minimize the pair of the common table and the sorted sequence.
We use a fixed order on the common tables for each~$b$.
For example, we can compare the lists of their entries lexicographically.
The ranks depend only on the common table.
Thus every feasible assignment for a winning table gives us the full ranks we need for decoding.

The temporary types occur nowhere in the pair we minimize.
We have thus minimized over the actual probe choices and child copies, which are carried to one another by every isomorphism.
The resulting numbered copy with parent words is invariant, and the total time is~$2^{O(b^2)}(n+L)^{O(1)}$.
\end{proof}

\paragraph{The order of a child.}
Let~$q=\rho(X)$ in Lemma~\ref{lem:rwportminor}.
For every child~$Y$ we can separate the columns belonging to its siblings from those outside~$X$, which gives
\[
  \rho(Y)\le \rk M[Y,X\setminus Y]+\rk M[Y,V\setminus X]
           \le b+q.
\]
Thus when~$b,q=O(k)$, all child tables together have size at most~$\cost$, and we can compute the entire table for~$X$ within the same time bound by applying the lemma for every parent basis.

\section{Separating tangles}\label{sec:hierarchy}

We now turn to the question of how to divide our graph.
We begin with a simple example.
Take two disjoint cycles of length five and join them by an edge, as in Figure~\ref{fig:two-cycles}.
A cut of rank at most one leaves at least four vertices of each cycle on the same side.
Indeed, any partition of a 5-cycle into two and three vertices gives a cut matrix of rank two, as one easily checks by considering whether the two vertices are adjacent.
We can therefore orient every cut of rank at most one towards the first cycle, or we may orient all these cuts towards the second cycle.
The two orientations agree on many cuts, but they disagree on the cut given by the joining edge.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=ink,
    atom/.style={circle,draw=ink,line width=.65pt,fill=white,inner sep=2pt}]
  \foreach \i in {0,...,4}{
    \coordinate (a\i) at ({1.14*cos(72*\i)},{1.14*sin(72*\i)});
    \coordinate (b\i) at ({4.4-1.14*cos(72*\i)},{1.14*sin(72*\i)});
  }
  \fill[teal!8] (0,0) circle (1.36);
  \fill[rust!8] (4.4,0) circle (1.36);
  \foreach \p in {a,b}{\draw[ink,semithick] (\p0)--(\p1)--(\p2)--(\p3)--(\p4)--cycle;}
  \draw[ink,semithick] (a0)--(b0);
  \foreach \i in {0,...,4}{
    \node[atom] at (a\i) {};
    \node[atom] at (b\i) {};
  }
  \draw[ink,densely dashed] (2.2,-1.2)--(2.2,1.2);
  \draw[teal,-{Stealth[length=2mm]},thick] (2.09,.52)--(1.19,.52);
  \draw[rust,-{Stealth[length=2mm]},thick] (2.31,.52)--(3.21,.52);
  \node at (0,0) {$A$};
  \node at (4.4,0) {$B$};
\end{tikzpicture}
\caption{Two tangles of order two.
On the indicated cut one tangle chooses the side containing~$A$, the other the side containing~$B$.
In each orientation any three chosen sides have at least two vertices of the corresponding cycle in common.}
\label{fig:two-cycles}
\end{figure}

We will use such disagreements to divide the graph into pieces.
Once we have computed the table of a piece, we would like to treat the whole piece as a single vertex for the purpose of finding further cuts.
In doing so we must be careful to keep all its different exterior neighborhoods.
It is convenient, therefore, to keep the original graph and change only the sets we allow as sides of cuts.

\subsection{Atoms and cuts}

At any point in the recursion we have a partition~$\atoms$ of~$V$ into nonempty sets, which we call \emph{atoms}.
We identify a set of atoms with the set of vertices it contains whenever this causes no confusion.
More formally, for~$X\subseteq\atoms$ we put
\[
           \up X=\bigcup_{A\in X} A,\qquad
           \lambda(X)=\rho(\up X).
\]
We say that~$\lambda(X)$ is the order of~$X$ and of the cut with sides~$X$ and~$\atoms\setminus X$.
A contraction simply replaces several atoms by their union.
It does not change any entry of the adjacency matrix.

Let us recall the two inequalities for cut rank that we will use repeatedly.
The function~$\rho$ is symmetric by transposition and submodular by the dimension formula.
To see the latter, take the columns indexed by~$X$ in both blocks of the matrix~\mbox{$[I\ M]$}.
Their span has dimension~$|X|+\rho(X)$, since the identity columns allow us to clear precisely the coordinates in~$X$.
On taking two sets of columns, the sum of their spans is the span for the union, and their intersection contains the span for the intersection.
This gives submodularity, as the cardinality terms cancel.
The same properties hold for~$\lambda$.
In particular, for all sets~$A,B\subseteq\atoms$ we have
\begin{align}
  \lambda(A\cap B)+\lambda(A\cup B)&\le\lambda(A)+\lambda(B),
       \label{eq:sub}\\
  \lambda(A\setminus B)+\lambda(B\setminus A)&\le
       \lambda(A)+\lambda(B).\label{eq:posi}
\end{align}
Here the second inequality follows from the first by replacing~$B$ by its complement.
It is often called \emph{posimodularity}.

In a recursive call at most one atom is \emph{passive}.
It stands for all vertices outside the piece we are currently considering.
The other atoms are \emph{active}, and we already have their tables.
Our task is to compute the table for the union of the active atoms.
The passive atom is taken into account in every cut-rank computation.
Initially the atoms are the individual vertices, all of them active.
We shall make sure that every atom has order at most~$k$.
As the active atoms together have at most one atom in their complement, their union also has order at most~$k$.

\subsection{Which sets shall we contract?}\label{sec:tangles}

The two cycles in our example suggest that, instead of trying to locate a highly connected part by its vertices, we may describe it by the sides of the cuts that point towards it.
We use the following version of a tangle for a connectivity function, as in~\cite{rs,gs-tangle}.

\begin{definition}
A \emph{tangle of order~$p$}, where~$p\ge1$, chooses one of the two sides of each cut of order less than~$p$.
We call the chosen side \emph{big} and the opposite side \emph{small}.
No singleton is big and any three big sides have nonempty intersection, where repetitions are allowed.
The empty choice is the tangle of order zero.
\end{definition}

We will often use the following simple consequence.
A side of order less than~$p$ that is covered by two small sides must itself be small.
Indeed, if it were big, it would have empty intersection with the two big sides opposite the covering sides.
In particular, any subset of a small side is small as long as its order is less than~$p$.
Restricting the choices to cuts of order less than~$p'$ gives a tangle of order~$p'$ for every~$p'\le p$.

If there are only one or two active atoms, we return the given table or use the binary rule of Section~\ref{sec:states}.
Suppose now that there are at least three.
We look for the least integer~$j\in\{0,\ldots,k\}$ for which there are two distinct tangles of order~$j+1$.
If there is no such integer, we call the current problem \emph{terminal}.
We will deal with terminal problems in Sections~\ref{sec:suitable}--\ref{sec:metric}.

Suppose that we have found~$j$.
All tangles of order~$j+1$ agree on cuts of order less than~$j$.
We say that a side \emph{distinguishes} two tangles if one of them chooses the side and the other its complement.
Among the distinguishing sides that avoid the passive atom, we choose all those that are minimal under inclusion.
There is at least one such side, as we can always take the side avoiding the passive atom.
Every chosen side has order exactly~$j$, and both sides of its cut contain at least two atoms, since each is big in some tangle.

The advantage of taking the minimal sides is that we can process all of them at the same time.
We recall the argument from~\cite{gs-tangle,hex}, as the way in which minimality is used will also be important when we move cuts across a contracted atom.

\begin{lemma}\label{lem:disjoint}
The chosen sides are pairwise disjoint.
\end{lemma}
\begin{proof}
Suppose that two distinct chosen sides~$E$ and~$F$ meet.
Neither contains the other.
We distinguish two cases according to how the tangles orient the two cuts.

Suppose first that some tangle takes~$E$ big and~$F$ small, and another takes~$F$ big and~$E$ small.
If the order of~$E\setminus F$ were at most~$j$, then this difference would be big in the first tangle, as otherwise it and~$F$ would cover~$E$ by two small sides.
It would be small in the second tangle, since it is contained in~$E$.
This contradicts the minimality of~$E$.
By symmetry, both differences have order greater than~$j$, contrary to~\eqref{eq:posi}.

Otherwise, since each of the two sides distinguishes tangles, some tangle takes both sides big and another takes both small.
Each of~$E\cap F$ and~$E\cup F$ would then distinguish these tangles if its order were at most~$j$.
Hence the intersection has order greater than~$j$ by minimality, and the union has order at least~$j$ by agreement on all cuts of lower order.
This contradicts~\eqref{eq:sub}.
\end{proof}

We first solve a problem inside each chosen side~$E$, contracting its complement to one passive atom.
We then solve one further problem, which we call the \emph{central problem}.
Here we replace every chosen side by a single active atom with the table we have just computed.
If we had a passive atom before, it stays passive.
All new atoms have order~$j\le k$.

To see that the recursion has linear size, give a problem with~$s$ active atoms the value~$s-1$.
Replacing a side~$E$ by one atom lowers this value by~$|E|-1$, which is precisely the value of the problem inside~$E$.
All the new values are positive, since no chosen side contains all the active atoms.
They add up to the old value, and every nonterminal step creates at least two subproblems.
This proves the claimed bound on the number of calls.

\subsection{Rounding a cut}\label{sec:rounding}

We shall often find a cut in a rank decomposition of the original graph.
Of course, this cut may divide an atom that we have already contracted.
We show that we can put the whole atom on one side, without increasing the cut rank.
For active atoms we gain a little more.
Whenever we have to move vertices, we save at least one unit of rank.
Thus a cut of small rank can divide only a few active atoms.

\begin{lemma}\label{lem:round}
The following hold in every recursive call.
\begin{enumerate}
\item A cut of~$G$ of rank~$q$ divides at most~$q$ active atoms.
We can move vertices to make the cut respect all atoms without increasing its rank.
We can also do this just for a specified family of active atoms, keeping every vertex outside them on its original side.
\item Given~$s\ge 6k$ active atoms, there is a cut of~$\atoms$ of order at most~$k$ with at least~$s/6$ of the specified atoms on each side.
\end{enumerate}
\end{lemma}

\begin{proof}
It is useful to remember how a current atom arose.
Whenever we merged several atoms, we make the new atom their parent.
This gives a forest with the current atoms at its roots.
In the central problem we record only the merge of the atoms in~$E$.
The contractions made while computing the table inside~$E$ belong to a different recursive call.
An active atom has only active descendants, since the passive atom can only become part of a new passive atom.

Consider an active merge of order~$j$ and divide its children into two nonempty groups.
One group must have order greater than~$j$.
Indeed, otherwise a tangle choosing~$E$ big must choose at least one of the groups big.
A tangle choosing~$E$ small chooses both groups small.
Thus a proper subset of~$E$ would already distinguish the two tangles.
At the passive merge of the complement of~$E$ the same argument shows that one group has order at least~$j$, since two groups of lower order would give disagreement below~$j$.

We now work from the leaves of the forest towards its roots.
Suppose that the current cut divides a merged set~$H$.
Its two parts are unions of whole children, as these have already been dealt with.
By the preceding paragraph we can choose a side~$S$ of the cut with~$\rho(S\cap H)\ge\rho(H)$, with strict inequality at an active merge.
Moving all of~$H$ to that side gives
\[
           \rho(S\cup H)
           \ \le\ \rho(S)+\rho(H)-\rho(S\cap H)
           \ \le\ \rho(S).
\]
Each active atom divided by the original cut requires at least one strict decrease in its own tree.
The trees are disjoint, so there are at most~$q$ such atoms.
If we only want to round a specified family of active atoms, we process just their trees.
This proves~\textup{(i)}.

For~\textup{(ii)}, mark one original leaf in each of the~$s$ atoms.
Some edge of the rank decomposition has at least~$s/3$ marks on either side.
To see this, walk towards a branch containing more than half the marks as long as there is one.
We stop at an inner node, and the largest of the at most three incident branches contains between a third and a half of the marks.
Now round the cut given by the edge leading to this branch.
An active merge can move at most one mark, and a passive merge moves none.
As the initial rank is at most~$k$, each side still has at least~\mbox{$s/3-k\ge s/6$} marks after rounding.
\end{proof}

\subsection{The searches we use}\label{sec:search}

We collect the algorithmic facts we shall need.
It may seem costly to find a tangle, since the number of cuts even of order one can be exponential.
Fortunately, a short list of witnesses suffices to tell us which side of a cut is big.
To count cuts we use a different idea.
We work up a tree on the atoms, keeping only a basis for the rows and columns that can still affect the answer.
A \emph{branch tree} on~$\atoms$ is defined just like a rank decomposition, with the atoms as leaves and orders measured by~$\lambda$.

\begin{lemma}\label{lem:queries}
Given a branch tree of width~$O(k)$ on the atoms, we can carry out the following operations in time~$\cost$.
\begin{enumerate}
\item For a given order~$p\le k+1$, list all tangles of that order.
For each tangle we obtain at most~$4^p$ sets of at most~$p$ atoms each, called \emph{witnesses}.
A side of order less than~$p$ is big if and only if it contains a witness.
\item Count simultaneous choices of a fixed number of sides, each of order at most a given bound~$O(k)$.
For every atom we may prescribe the allowed patterns of membership in the sides.
We may keep track of a fixed number of sums of nonnegative integer weights, bounded by~$2^{O(k)}n^{O(1)}$.
We may also maximize a sum of rational weights, breaking ties by a fixed number of further such sums.
Here a weight may depend on the atom and its membership pattern, and rational weights may have bit length polynomial in~$n+2^{O(k^2)}$.
\item For feasibility, optimization and listing we may in addition require that a side be big or small for a specified tangle.
We allow a fixed number of such requirements, each on a cut of order below that of the tangle.
For listing all solutions, or just the optimal ones, the time bound applies per output, including the time to start and to finish.
\end{enumerate}
\end{lemma}

We prove the lemma in Appendix~\ref{sec:queries}.
Let us explain here how we use it to find the minimal sides of Lemma~\ref{lem:disjoint}.
For each ordered pair of distinct tangles of order~$j+1$, try every pair of witnesses~$W,W'$ from their respective lists.
We seek a side of minimum order containing~$W$, disjoint from~$W'$ and avoiding the passive atom.
We skip infeasible pairs and discard every optimum of order different from~$j$.
This last condition is important, as a choice of witnesses may force us to separate more than the two tangles.

Among the minimum sides satisfying these constraints there is a least one under inclusion, since they are closed under intersection by~\eqref{eq:sub}.
We find it by minimizing cardinality at the optimum.
Every side we obtain distinguishes the tangles.
Conversely, if~$E$ is a minimal distinguishing side, choose opposing witnesses in~$E$ and its complement.
For this pair the minimum order is~$j$, and the least minimizer is contained in~$E$, so it equals~$E$.
It remains to remove duplicates and strict supersets.
This fits the time bound since there are only linearly many tangles of any given order by Lemma~\ref{lem:number}.

There is one point left to justify.
The tree in Lemma~\ref{lem:queries} must have the current atoms as leaves, whereas the tree we started with has the original vertices as leaves.
We obtain the required tree in the next section, using only the contractions already made.

\section{Keeping the cut rank small}\label{sec:refinement}

Let us come back to the matching in Figure~\ref{fig:matching}.
What goes wrong in this example is that we have lost sight of the vertices that we have put aside.
We shall now show how to use these very vertices to find a good division of the remaining piece.
Only a few of them will be needed.
We first explain the construction for a single piece and then show how to use it for several different sequences of cuts.

\subsection{Minimum cuts with prescribed markers}

Let~$Y$ be a set of active atoms and let~$H=\up Y$.
In Section~\ref{sec:states} we used the rows of the cut matrix on the side of~$H$ to name the ports.
For the moment, let us look at the same cut from the other side.
If the order of~$Y$ is~$b$, we can choose~$b$ vertices outside~$H$ whose neighborhoods in~$H$ span all the neighborhoods from that side.
We would like to divide these vertices as evenly as possible, and then to divide~$Y$ at as little cost as possible.
We shall call a subset~$T$ of~$Y$ a \emph{test}.
Applying this test to~$S\subseteq Y$ means taking the two parts~$S\cap T$ and~$S\setminus T$ and omitting empty parts.

The next lemma is the main reason why we can use this idea in a canonization algorithm.
At least one of the tests does what we want on~$Y$.
Moreover, \emph{every} test is harmless on \emph{every} subset of~$Y$.
This allows us to use all the tests and thus to avoid making an arbitrary choice.

\begin{lemma}\label{lem:repair}
Let~$Y$ be a set of active atoms of order~$b>3k$.
We can find an equivariant family~$\mathcal T$ of tests on~$Y$ in time~$2^{O(b^2)}n^{O(1)}$ with the following properties.
\begin{enumerate}
\item For every~$T\in\mathcal T$ and every~$S\subseteq Y$,
\begin{equation}\label{eq:clip}
       \max\{\lambda(S\cap T),\lambda(S\setminus T)\}\le\lambda(S).
\end{equation}
\item For some~$T\in\mathcal T$ the two parts of~$Y$ have order at most~$\lfloor 2b/3\rfloor+k<b$.
\end{enumerate}
Furthermore, each ordered basis of the ports of~$H$ gives an order of the tests that is preserved when we transport the basis.
\end{lemma}

\begin{proof}
Choose an ordered basis among the distinct rows of~\mbox{$M[V\setminus H,H]$}.
We introduce one new vertex for each basis row and join it to the vertices of~$H$ as specified by that row.
We call the new vertices \emph{markers} and write~$J$ for their set.
We keep the graph induced by~$H$ and allow any simple graph on~$J$.
In this auxiliary graph we use the atoms of~$Y$ and the singleton markers as atoms, and write~$\gamma$ for the resulting cut-rank function.
For every set~$S\subseteq Y$ we have
\begin{equation}\label{eq:orders}
                         \gamma(S)=\lambda(S).
\end{equation}
Indeed, when restricted to the vertices of~$\up S$, the rows of the markers still span the same space as all the exterior rows.
The edges among the markers have no influence on this equality.

Fix a subset~$A\subseteq J$.
Among all sets~$C$ with~$C\cap J=A$ take one of minimum order~$\gamma(C)$, and among these take the least one under inclusion.
As the intersection of two minimizers is again a minimizer, this determines~$C$ uniquely.
Our test is~$T=C\cap Y$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=ink,
    guide/.style={draw=rust,line width=.9pt,densely dashed},
    marker/.style={circle,draw=ink,line width=.65pt,inner sep=2.1pt}]
\foreach \j/\title in {0/C,1/{C\cup S},2/{C\setminus S}}{
 \begin{scope}[xshift=\j*4.85cm]
   \fill[teal!20] (0,0) rectangle (1.95,2.1);
   \ifcase\j
     \draw[teal,thick] (1.95,0)--(1.95,2.1);
   \or
     \fill[teal!20] (1.94,.37) rectangle (2.92,1.34);
     \draw[teal,thick] (1.95,0)--(1.95,.37)--(2.92,.37)
       --(2.92,1.34)--(1.95,1.34)--(1.95,2.1);
   \or
     \fill[white] (.98,.37) rectangle (1.96,1.34);
     \draw[teal,thick] (1.95,0)--(1.95,.37)--(.98,.37)
       --(.98,1.34)--(1.95,1.34)--(1.95,2.1);
   \fi
   \draw[ink,semithick] (0,0) rectangle (3.9,2.1);
   \draw[guide] (.98,.37) rectangle (2.92,1.34);
   \node[text=rust,fill=white,inner sep=1.5pt] at (1.95,.86) {$S$};
   \foreach \x in {.45,1.47} \node[marker,fill=teal] at (\x,1.75) {};
   \foreach \x in {2.43,3.45} \node[marker,fill=white] at (\x,1.75) {};
   \node at (1.95,-.37) {$\title$};
 \end{scope}
}
\end{tikzpicture}
\caption{The circles are the markers.
The dashed set~$S$ contains no marker, so adding it to the shaded side or removing it leaves all markers on their prescribed sides.
Neither change can lower the order of a minimum cut.}
\label{fig:markers}
\end{figure}

To prove~\textup{(i)}, observe that changing the side of any vertices in~$\up S$ does not change the choice of sides for the markers.
In particular, both~$C\cup S$ and~$C\setminus S$ satisfy the same prescription as~$C$, as shown in Figure~\ref{fig:markers}.
By minimality and by~\eqref{eq:sub} and~\eqref{eq:posi} applied to~$\gamma$, we get
\begin{align*}
 \gamma(S\cap C)
    &\le \gamma(S)+\gamma(C)-\gamma(C\cup S) \le \gamma(S),\\
 \gamma(S\setminus C)
    &\le \gamma(S)+\gamma(C)-\gamma(C\setminus S) \le \gamma(S).
\end{align*}
All sets on the left contain only atoms from~$Y$.
Hence \eqref{eq:orders} gives~\eqref{eq:clip}.

We take all ordered bases, all graphs on the markers and all choices of~$A$.
To see why this gives~\textup{(ii)}, let us now choose actual vertices realizing one of the bases and give the markers the edges between these vertices.
Our auxiliary graph is then an induced subgraph of~$G$.
Mark the~$b$ chosen vertices in a rank decomposition of width~$k$.
As in the proof of Lemma~\ref{lem:round}, some edge separates them into two sets of size at least~$b/3$ each.
Round this cut only on the atoms of~$Y$, so the marked vertices stay where they are, and restrict it to the auxiliary graph.
Its order is still at most~$k$.
For the corresponding choice of~$A$ we thus have
\[
  \gamma(C)\le k,\qquad
  \gamma(A)\ge |A|\ge b/3,\qquad
  \gamma(J\setminus A)\ge |J\setminus A|\ge b/3.
\]
The lower bounds hold because the marker rows are independent already on~$H$.
Since the complement of~$Y\cup C$ consists of the markers in~$J\setminus A$, submodularity gives
\[
 \lambda(Y\cap C)
 \le \gamma(Y)+\gamma(C)-\gamma(J\setminus A)
 \le b+k-b/3.
\]
The same calculation with the complement of~$C$ in place of~$C$ gives the bound on~$\lambda(Y\setminus C)$.
In particular both parts are nonempty.

There are at most~$2^b$ distinct exterior rows, so we consider at most~$2^{b^2}$ ordered bases.
There are~$2^{\binom b2}$ graphs on the markers and~$2^b$ choices for~$A$.
For each of these choices we minimize a submodular function and break ties by minimum cardinality, as explained in Appendix~\ref{sec:sfm}.
This takes polynomial time per choice.

Finally, let us fix an ordered basis of the ports of~$H$.
An exterior row is now specified by its bits on the basis ports.
Indeed, each exterior vertex defines a linear functional on the port space, and the values on a basis determine the functional.
Thus we can order all the choices lexicographically by their basis words, the marker adjacency matrix and the indicator of~$A$.
We list a repeated test only at its first occurrence.
This ordering uses no representatives of equal exterior rows.
\end{proof}

\paragraph{A tree for the cut queries.}
We can now supply the tree promised at the end of Section~\ref{sec:search}.
We put the passive atom, if present, on one side of the root and all active atoms on the other.
Whenever a set of at least two active atoms has order at most~$3k$, we split off any one of its atoms.
The remaining set has order at most~$4k$ by~\eqref{eq:posi}.
At order above~$3k$ we use any one of the tests from Lemma~\ref{lem:repair} that lowers both orders.
We can find one simply by trying them all.
In this way we obtain a tree of width at most~$4k$, after suppressing a root of degree two.
Here arbitrary choices are allowed since the tree is used only to answer queries.
In particular, we did not have to find the tangles on the current atoms in order to construct this tree.

\paragraph{Using the same cuts for canonization.}
For canonization we proceed a little differently.
We partition~$Y$ according to membership in \emph{all} the tests of Lemma~\ref{lem:repair}.
Thus two atoms belong to the same part if and only if no test separates them.
To see that the order of every part is at most~$\lfloor 2b/3\rfloor+k$, imagine applying the test of~\textup{(ii)} first.
By~\textup{(i)}, none of the other tests can increase the order of a part.
We repeat this operation on any part of order above~$3k$ and denote the final partition by~$\mathcal R(Y)$.
If~$\lambda(Y)\le3k$, we put~\mbox{$\mathcal R(Y)=\{Y\}$}.

There is one further observation that will be useful.
Suppose we would like to apply the partition found on~$Y$ to a smaller set~$S\subseteq Y$.
The resulting partition of~$S$ consists of the nonempty intersections of~$S$ with the parts, and is called the \emph{trace} on~$S$.
At each step we can use the marker tests on the current subset in any order, since~\eqref{eq:clip} applies to every subset.
Thus all orders in the construction of the trace are at most~$\lambda(S)$.

For clarity, let us also describe the work involved in putting the tables together.
At a single marker step on~$Y$ we try all orders of the tests given by bases of the ports of~$\up Y$, even when taking the trace on a smaller set.
For any one order we have a sequence of binary splits.
We omit empty parts, skip tests that do not split the current part, and use the binary rule of Section~\ref{sec:states}.
All orders lead to the same parts, so we need their tables only once.
If the starting order is~$O(k)$, this costs~$\cost$ at each marker step.
Since each actual step divides a nonempty set into at least two parts, the tree of marker steps has fewer than~$2n$ nodes.
In particular the entire operation, also on a trace, costs~$\cost$ given the tables of its final parts.

\subsection{One partition for several orders of the tests}\label{sec:sweep}

We return to the examples of the proof sketch.
Suppose that our ordinary tests have small order, but that different orders of applying them may require different marker cuts.
We would like to make just one collection of recursive calls, independently of the order in which the tests were made.

To see why this needs an argument, consider again the four independent edges~$a_i b_i$ of Figure~\ref{fig:matching}, with~$k=1$ and the vertices as atoms.
Compare the two tests
\[
           A=\{a_1,a_2,a_3,a_4\},\qquad
           B=\{a_1,b_1,a_2,b_2\}.
\]
After applying~$A$ first, both sides have order four.
The marker operation separates every vertex on each side.
Indeed, the four marker rows are unit vectors, and with no edges among markers the unique minimum cut of rank zero places each vertex together with its matching marker.
All marker assignments are tried.
If we start with~$B$, on the other hand, the first two parts have order zero.
Applying~$A$ to these two parts gives four pairs of order two, so we never introduce markers.
The two outcomes are shown in Figure~\ref{fig:orders}.

\begin{center}
\begin{minipage}{\linewidth}
\captionsetup{type=figure}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=ink,
    group/.style={rounded corners=3pt,draw=teal,fill=pale,line width=.65pt},
    arr/.style={-{Stealth[length=2mm]},draw=ink,line width=.65pt},
    head/.style={font=\small\sffamily\bfseries}]
  \node[head] at (0,1.92) {After the first test};
  \node[head] at (7.5,1.92) {At the end};
  \foreach \h/\first/\second in {0/A/B,-2.36/B/A}{
    \begin{scope}[yshift=\h cm]
    \node[anchor=east] at (-2.17,.73) {Test~$\first$};
    \ifdim\h pt=0pt
      \foreach \y in {.34,1.12}{
        \draw[group] (-1.84,\y-.31) rectangle (1.84,\y+.31);
        \foreach \x in {6.15,7.05,7.95,8.85}
          \draw[group] (\x-.37,\y-.31) rectangle (\x+.37,\y+.31);
      }
      \draw[arr] (2.1,.73)--(5.4,.73)
         node[midway,above=2pt] {Use markers}
         node[midway,below=2pt] {then test~$\second$};
    \else
      \foreach \x in {-.9,.9}{
        \draw[group] (\x-.82,.03) rectangle (\x+.82,1.43);
        \foreach \y in {.34,1.12}
          \draw[group] (\x+7.5-.82,\y-.31) rectangle (\x+7.5+.82,\y+.31);
      }
      \draw[arr] (2.1,.73)--(5.4,.73)
          node[midway,above=2pt] {Test~$\second$};
    \fi
    \foreach \x/\i in {-1.35/1,-.45/2,.45/3,1.35/4}
      \foreach \y/\letter in {1.12/a,.34/b}
        \foreach \offset in {0,7.5}
          \node at (\x+\offset,\y) {$\letter_{\i}$};
    \end{scope}
  }
\end{tikzpicture}
\caption{Each box is one part of the matching from Figure~\ref{fig:matching}.
If we start with~$A$, the two parts have order four, so we use markers straight away.
If we start with~$B$, no order exceeds two.
To pass from the four pairs at the bottom right to the eight singletons above them, it suffices to apply the marker cuts to the pairs.}
\label{fig:orders}
\end{minipage}
\end{center}

In this example we can simply use the finer partition.
In general neither partition need refine the other.
We show that we can always use their common refinement, and that we can do the same for any family of orders that we can afford to list.

\begin{lemma}\label{lem:sweep}
Let~$X$ be a set of active atoms of order at most~$3k$.
Suppose that we are given tests on~$X$ of order~$O(k)$, at least one of which divides~$X$ into two nonempty parts.
Suppose further that in time~$\cost$ we can list a nonempty equivariant family of linear orders of these tests.

Then in time~$\cost$ we can find a single equivariant proper partition of~$X$ that refines every test and whose parts have order at most~$3k$.
Given the tables of its parts we can compute the table of~$X$ within the same time bound.
\end{lemma}

\begin{proof}
For each listed order~$\sigma$ we construct a partition tree~$T_\sigma$ rooted at~$X$.
We take the tests in order~$\sigma$.
For each test~$A$, we divide every current part~$Y$ into the nonempty sets among~$Y\cap A$ and~$Y\setminus A$.
Their orders are at most~$3k+\lambda(A)$ by~\eqref{eq:sub} and~\eqref{eq:posi}.
Before going on to the next test we apply the marker refinement~$\mathcal R$ to each new part.
Hence every part again has order at most~$3k$.
We keep the marker steps in our tree, so that we can later apply them on subsets.
At the end, every leaf of~$T_\sigma$ lies entirely on one side of each original test.

Take the common refinement of the leaf partitions of all the trees.
In other words, two atoms are in the same part if they lie in the same leaf in every tree.
Clearly this is a proper equivariant partition.
We still have to bound the orders of its parts and to show how to compute the table of~$X$.

To this end, start with any of the trees, and then apply the others in any order.
When applying the next tree to a current part~$D$, intersect each of its nodes with~$D$, omitting empty sets and suppressing nodes with only one child.
As all original tests were made in the first tree, no such test in any later tree can divide~$D$, or any subset of~$D$, any further.
The only steps left are traces of marker steps.
Hence from the end of the first tree onwards the order of every set we encounter is at most~$3k$.
We arrive at exactly the claimed common refinement.

At first sight we seem to have introduced yet another ordering problem, since we have to decide in which order to use the trees.
Here it suffices to choose the first one.
Once~$\sigma$ is fixed, we number the tests in that order.
Every other listed order is now a permutation of this list of numbers, and we take these permutations in lexicographic order.
We try every listed order as the first one.
The resulting family of sequences of trees is therefore equivariant.

For each sequence we work backwards from the tables of the common parts, using the binary rule and the procedure for marker steps on subsets.
We then take the least result for each basis of~$\up X$.
If there are~$r$ listed orders, we use only~$r$ sequences of~$r$ trees each.
For each of these trees we take traces on at most~$n$ current parts.
All this costs~$\cost$, since the length of the list is bounded by the time to write it.
Most importantly, the tables of the common parts are computed only once.
\end{proof}

\paragraph{The case of few atoms.}
Here is a first application, which will save us several small cases later on.
If a nonempty piece has order~$O(k)$, we may always apply~$\mathcal R$ first to bring its order down to~$3k$.
When the piece has fewer than~$6k$ atoms, use the singleton atoms as tests and try all their orders.
There are fewer than~$(6k)!$ such orders, and every atom has order at most~$k$.
By Lemma~\ref{lem:sweep} the final parts are the individual atoms, whose tables we already have.
For one atom there is nothing to do.
This gives a direct procedure for all pieces with fewer than~$6k$ atoms, regardless of the tangle.

\section{Dividing a suitable set}\label{sec:suitable}

We now come to a terminal problem of Section~\ref{sec:hierarchy}.
Let~$p$ be the largest integer at most~$k+1$ for which a tangle of order~$p$ exists, allowing~$p=0$.
There is just one such tangle, and at every smaller order the unique tangle is its restriction.
In the rest of the proof, small and big will always refer to this tangle, unless stated otherwise.

We now seek a proper subset of the current piece.
It should contain a fair proportion of the atoms of the piece and have cut rank at most that of the piece itself.
The latter condition is quite restrictive.
For example, the whole vertex set of a connected graph has cut rank zero, whereas every proper nonempty subset has positive cut rank.
We first specify a collection of sets for which we can meet both requirements.
We follow the idea of suitable sets in~\cite[Section~6.1]{hex}.

Call a set~$X\subseteq\atoms$ \emph{weak} if it is contained in a small side.
We call~$X$ \emph{suitable} if it is weak or if its complement in~$\atoms$ cannot be covered by two small sides.
The useful point about the definition is that every subset of a suitable set is again suitable.
Indeed, a subset of a weak set is weak, and in the second case the complement only grows when we pass to a subset.
For~$p=0$ there are no small sides and every set is suitable.

\subsection{A balanced subset}

To find a fairly large subset, let us give equal weight to all atoms of~$X$ and weight zero to the remaining atoms.
If a family of cuts contains no balanced cut, we can orient each of its cuts towards the side with almost all the weight.
For low-order cuts this gives us a tangle, and we already know which tangle it must be.
This will give us the following lemma.

\begin{lemma}\label{lem:suitable}
Let~$X$ be a suitable set of at least~$6k$ active atoms.
There exists a subset~$Z\subseteq X$ such that
\[
           |X|/6\le |Z|\le 5|X|/6
           \qquad\text{and}\qquad
           \lambda(Z)\le\lambda(X).
\]
\end{lemma}

\begin{proof}
Let~$\mu$ be the uniform probability measure on~$X$, extended by zero to the remaining atoms, and put~$q=\lambda(X)$.
Suppose that no cut of order at most~$t$ has mass at least~$1/3$ on each side.
Choosing the side of mass greater than~$2/3$ for every such cut then gives a tangle of order~$t+1$.
Indeed, no singleton can be chosen, and the complements of any three chosen sides have total mass less than one.

Suppose first that~$X$ is weak.
Among the small sides containing~$X$ take one of minimum order, say~$u$.
We have~$u\le q$, since otherwise~$X$ itself would be a small side of order less than~$u$.
There must be a cut of order at most~$u$ with both masses at least~$1/3$.
Otherwise the tangle of order~$u+1$ just constructed would choose our small side containing~$X$ as big, contradicting uniqueness.
Let~$Y$ be the small side of such a balanced cut.
If we had~$\lambda(X\cap Y)>q$, then by~\eqref{eq:sub},
\[
           \lambda(X\cup Y)<\lambda(Y)\le u.
\]
But~$X\cup Y$ is covered by two small sides and would hence be a small side containing~$X$, contrary to the choice of~$u$.
We may therefore take~$Z=X\cap Y$.

Suppose next that~$X$ is suitable and not weak.
If~$p\le k$, the same mass argument gives a cut of order at most~$p$ with both masses at least~$1/3$, as there is no tangle of order~$p+1$.
If~$p=k+1$, Lemma~\ref{lem:round} gives a cut of order at most~$k$ with both masses at least~$1/6$.

Write~$Y$ and~$\overline Y$ for the two sides.
If the intersections of~$X$ with both sides had order greater than~$q$, then both~\mbox{$X\cup Y$} and~\mbox{$X\cup\overline Y$} would have order less than~$\lambda(Y)\le p$.
They would both be big since neither can be a small side containing~$X$.
Their intersection is~$X$, so the two opposite small sides would cover the complement of~$X$.
This contradicts suitability.
Hence one of the two intersections has the required order, and we take it for~$Z$.
\end{proof}

\subsection{Using the space spanned by the ports}\label{sec:hyper}

We know now that there is a good subset.
We cannot simply take the first one we find, since on an isomorphic graph we might find a quite different one.
Nor do we want to try all subsets of the given size and order.
To decide which subsets to use, let us ask whether their ports already span the whole port space of~$\up X$.

We may assume that~$|X|\ge6k$ and that~$q=\lambda(X)\le3k$.
Otherwise we use the procedure for few atoms or the marker refinement of Section~\ref{sec:refinement}.
Let~$\mu$ again give equal mass to the atoms of~$X$, with total mass one.

\paragraph{Looking in a hyperplane.}
Any proper subspace of the port space is contained in a hyperplane, that is, a subspace of codimension one.
For each such hyperplane~$H$, let~$X_H$ consist of all atoms of~$X$ for which the port of every vertex lies in~$H$.
This is a proper subset, as all ports together span the space.
We would like to take a large subset of~$X_H$ of small order.
For this purpose we give a reward for mass and charge for order.
Among all sets~$Y\subseteq X_H$ we maximize
\begin{equation}\label{eq:hyperplane}
                   128(q+1)\mu(Y)-\lambda(Y).
\end{equation}
We choose~$128$ so that even~$\binom72$ sets of mass~$1/128$ together have mass less than~$1/6$.
We shall apply this estimate to pairwise intersections.

There is a unique largest maximizer~$A_H$.
Indeed, the objective is supermodular, so the union of any two maximizers is again a maximizer.
We can compute~$A_H$ by minimizing the negative of the objective after multiplication by~$|X|$, breaking ties by greatest cardinality.
This is the elementary submodular minimization of Appendix~\ref{sec:sfm}.
Comparing with the empty set gives~$\lambda(A_H)\le128(q+1)$.

If at least one of the sets~$A_H$ is nonempty, we take them as our tests.
How do we order them?
Over~$\F$ each hyperplane is the kernel of a unique nonzero linear functional.
Thus a basis gives each hyperplane a distinct binary word of length~$q$.
We order the words lexicographically, skipping repeated tests, and try every basis among the ports.
This gives at most~$2^{q^2}$ orders of at most~$2^q-1$ tests.
Lemma~\ref{lem:sweep} gives the required proper partition and a way to compute the table from the tables of its parts.

\paragraph{When every hyperplane gives the empty set.}
What have we gained if the preceding search finds nothing?
In this case every subset~$Y$ of~$X$ with
\[
           \mu(Y)\ge 1/128 \qquad\text{and}\qquad \lambda(Y)\le q
\]
has ports spanning the whole port space of~$\up X$.
Otherwise~$Y$ would give a positive value in~\eqref{eq:hyperplane} for some hyperplane.
This also holds in dimension zero.
Looking only at the columns outside~$\up X$ now gives rank~$q$ already, so every such~$Y$ has order exactly~$q$.
In particular, every subset of~$X$ of order less than~$q$ has mass less than~$1/128$.

Take the family~$\mathcal F$ of all proper subsets of~$X$ that have order at most~$q$ and are as large as possible subject to these conditions.
By Lemma~\ref{lem:suitable} their common mass is at least~$1/6$, so each has order exactly~$q$.

Suppose first that every two distinct members cover~$X$.
Their complements in~$X$ are pairwise disjoint.
We use these complements as parts and, if anything is left, take it as one more part.
This includes the case where there is only one member of~$\mathcal F$.

To see why this gives a split with bounded unions, observe that every intersection of a nonempty subfamily has order at most~$q$.
Indeed, when we intersect a running intersection with a further member of~$\mathcal F$, their union is~$X$.
As~$X$ and the new member both have order~$q$, the order of the running intersection cannot go up by~\eqref{eq:sub}.
Now divide the parts into two nonempty groups.
The group containing the remainder, or either group if there is no remainder, is an intersection of members of~$\mathcal F$.
We simply intersect the members whose complements are in the other group.
Hence the rank between the two groups is at most~$q$, and we can use Lemma~\ref{lem:rwportminor}.

Finally, suppose that two members have proper union.
For any such pair the union must have order greater than~$q$, as it is strictly larger than either member.
Hence their intersection has order less than~$q$ by~\eqref{eq:sub}, and so has mass less than~$1/128$.
Pairs covering~$X$ have even smaller intersection mass, since all the members have the same size.
This leaves us with at most six members.
Indeed, the union of any seven would have mass at least
\[
                7\cdot\frac16-\binom72\frac1{128}
                 =1+\frac1{384},
\]
by subtracting all pairwise intersections.
We can now use the members themselves as tests and try all their orders in Lemma~\ref{lem:sweep}.

In the first case we have at most~$|X|$ members, and in the second at most six.
Thus in both cases we can list the family within our time bound by Lemma~\ref{lem:queries}.
We allow only subsets of~$X$ and use a cardinality counter with upper bound~$|X|-1$ to exclude~$X$ itself.

\paragraph{Finishing the recursion.}
We have obtained a single proper partition in each case.
In a split with bounded unions the exterior order of a child is at most~$2q$, since the columns outside~$\up X$ contribute at most another~$q$.
We apply the marker refinement if needed and proceed recursively on the parts.
All of them are suitable.
The recursive partition tree has fewer than~$2n$ nodes, and at each node the work apart from the recursive calls takes time~$\cost$.
In particular, we have proved that we can compute the table of any suitable set of active atoms of order~$O(k)$ in time~$\cost$.

\section{Entering the suitable-set recursion}\label{sec:initial}

Let us come back to a terminal call, and let~$X$ be the set of all active atoms.
Recall that~$\lambda(X)\le k$.
We can apply Section~\ref{sec:suitable} as soon as~$X$ is suitable.
To check this, we ask whether a small side contains~$X$ and whether two small sides cover~$\atoms\setminus X$.
Both questions are cut queries of Lemma~\ref{lem:queries}.

Suppose now that~$X$ is not suitable.
Then~$p\ge1$, and the complement of~$X$ is covered by two small sides.
As it contains at most one atom, even one small side suffices.
Consequently, \emph{no two small sides cover~$X$}, for otherwise three small sides would cover~$\atoms$.

This observation suggests the following approach.
We give the atoms of~$X$ weights of total mass one, and choose two small sides that together cover as much mass as possible.
Every piece inside either side is weak, so we only have to consider the part left over.
If a third small side covers an appreciable part of it, the three sides together cover more mass than any two small sides.
Hence the part left over after the third step is suitable as well.
If every small side covers very little of what is left, we shall use the argument of Section~\ref{sec:metric}.

There are two points to take care of.
First, many choices may be equally good, and we would like to try them all.
We shall see that a small penalty for the orders of the sides keeps the list short.
Second, two small sides may cover almost all atoms of~$X$.
We shall choose the weights so that every pair leaves us a fraction of the mass bounded from below in terms of~$k$ alone.
Throughout, we extend a distribution on a subset of~$\atoms$ by zero on the other atoms.

\subsection{How many choices can tie?}

We first give a simple counting argument, a weaker form of \cite[Lemma~6.2]{hex}.
Suppose that every two members of a family differ on a set of appreciable mass.
Then some point belongs to many members, but is missing from at least one of them.
If we keep only the members containing this point, we save one step in any chain of strictly decreasing intersections.

\begin{lemma}\label{lem:packing}
Let~$\mathcal F$ be a family of sets on a finite probability space with measure~$\mu$, and let~$0<\delta\le1$.
Suppose that~$\mu(S\setminus T)\ge\delta$ for all distinct~$S,T\in\mathcal F$.
If an intersection starting with one member of~$\mathcal F$ can decrease strictly at most~$d$ times as we intersect it with further members, then~$|\mathcal F|\le\delta^{-d}$.
\end{lemma}

\begin{proof}
We proceed by induction on~$d$.
We may assume that there are at least two members, which implies~$d\ge1$.
Write~$I$ for their common intersection.
Each member has mass at least~$\delta$ outside~$I$.
Hence, by averaging, some point~$x$ outside~$I$ lies in at least~$\delta|\mathcal F|$ members.
Any chain of intersections of members containing~$x$ can be extended by one strict decrease, simply by intersecting with a member missing~$x$.
By induction, at most~$\delta^{-(d-1)}$ members contain~$x$, which proves the claim.
\end{proof}

We now explain the penalty.
If two distinct optimal choices for one position have the same order, we can try their union and their intersection in place of one of them.
We shall break ties in favour of larger sides, so the union must have higher order.
By submodularity, the intersection then has lower order, and the saving in the penalty tells us how much mass the two choices must differ on.

\begin{lemma}\label{lem:penalty}
Let~$\mu$ be a probability distribution on~$\atoms$, and let~$0<\eta\le1$ with~$\log(1/\eta)=O(k)$.
Assume that the data are rational with bit lengths polynomial in~$n+2^{O(k^2)}$.
In time~$\cost$ we can produce either of the following lists.
\begin{enumerate}
\item All ordered pairs of small sides~$S,T$ maximizing
\[
           \mu(S\cup T)-\eta\bigl(\lambda(S)+\lambda(T)\bigr),
\]
with ties broken by maximum~$|S|+|T|$.
\item For a given set~$U\subseteq\atoms$, all small sides~$R$ maximizing~$\mu(R\setminus U)-\eta\lambda(R)$, with ties broken by maximum~$|R|$.
\end{enumerate}
Each list has at most~$2^{O(k^2)}$ entries.
\end{lemma}

\begin{proof}
Fix one position in the list of pairs, or the only position in the second list.
For~$i<p$, let~$\mathcal F_i$ consist of the distinct sides of order~$i$ occurring in this position.
In the first list, different members of~$\mathcal F_i$ may have different partners.
Whenever we replace a side in a pair, we keep its partner fixed.

No member of~$\mathcal F_i$ has a strictly larger small superset of order at most~$i$.
Indeed, replacing the member by this superset could only improve the score or leave it unchanged, and would increase the size in the tie break.

Let~$J$ be the intersection of one or more members of~$\mathcal F_i$, and suppose that intersecting with~$T\in\mathcal F_i$ decreases~$J$ strictly.
Then~$J\cup T$ strictly contains~$T$ and is covered by two small sides.
If its order were at most~$i$, it would be small, contrary to the preceding observation.
Hence by~\eqref{eq:sub},
\[
        \lambda(J\cap T)
        \le \lambda(J)+i-\lambda(J\cup T)
        \le \lambda(J)-1 .
\]
Thus there are at most~$i$ strict decreases.
In particular, two distinct members~$S,T$ are incomparable and their intersection is small of order at most~$i-1$.
Replacing~$S$ by~$S\cap T$ in a solution containing~$S$ saves at least~$\eta$ in the penalty and loses at most~$\mu(S\setminus T)$ in covered mass.
Optimality therefore gives~$\mu(S\setminus T)\ge\eta$.

By Lemma~\ref{lem:packing} we have~$|\mathcal F_i|\le\eta^{-i}$.
Summing over~$i<p\le k+1$ gives at most~$(k+1)\eta^{-k}$ choices per position.
Even the square of this bound is~$2^{O(k^2)}$.
To produce the lists we use Lemma~\ref{lem:queries}.
The mass and the sizes are sums of local weights, and we subtract the penalties at the root, where the exact orders are known.
\end{proof}

\subsection{Giving the atoms invariant weights}\label{sec:weights}

We would like to give more weight to atoms that the best pairs often miss.
To see why this can work, we first find a small subset of~$X$ that no two small sides cover.
Its uniform distribution would already give a good bound, but the choice of the subset may depend on the names of the atoms.
We use this distribution only to prove that our updates make progress.
In the algorithm we average over all best pairs at each step, using the multiplicative weights method~\cite{ahk}.

\begin{lemma}\label{lem:weights}
Suppose that no two small sides cover the nonempty set~$X$.
In time~$\cost$ we can compute an invariant probability distribution~$\mu$ on~$X$, with common denominator at most~$5n$, such that for every pair of small sides~$S,T$ we have
\[
             \mu\bigl(X\setminus(S\cup T)\bigr)
             \ge \frac{1}{2\cdot4^p}.
\]
\end{lemma}

\begin{proof}
For~$p=0$ we take the uniform distribution.
So assume~$p\ge1$ and put~$\beta=4^{-p}$.

\smallskip\noindent
\emph{A distribution for comparison.}
We use the decision tree of Lemma~\ref{lem:witness}.
At an internal node we have two sets, each contained in a small side.
For each set we take the largest small side of minimum order containing it.
We choose a point of~$X$ outside both sides, which is possible by assumption, and branch on adding it to the first or the second set.
As in Lemma~\ref{lem:witness}, we start with two empty sets and stop as soon as one of them lies in no small side.

Let~$H$ be the set of points chosen anywhere in this tree.
The depth is at most~$2p-1$, so~$|H|\le4^p$.
If two small sides covered~$H$, at each step we could follow a branch that assigns the new point to a side containing it.
Both sets would then stay inside their respective small sides all the way to a leaf, a contradiction.
Thus the uniform distribution~$\nu$ on~$H$ leaves mass at least~$\beta$ outside every pair of small sides.

\smallskip\noindent
\emph{The update.}
We start with the uniform distribution~$w$ on~$X$ and put~$\eta=\beta/(32(k+1))$.
At each step we use Lemma~\ref{lem:penalty} to list the ordered pairs of small sides maximizing
\begin{equation}\label{eq:weight-pairs}
          w(S\cup T)-\eta\bigl(\lambda(S)+\lambda(T)\bigr).
\end{equation}
Among these we keep all pairs of maximum~$|S|+|T|$.
The list is nonempty, as the empty side is small and repetitions are allowed.
For~$x\in X$, let~$r(x)$ be the fraction of these pairs that miss~$x$.
Their average uncovered mass is
\[
                         h=\sum_{x\in X}w(x)r(x).
\]
If~$h\ge7\beta/8$, we stop.
Otherwise we multiply the weight of~$x$ by~$1+r(x)/8$ and normalize, giving
\[
                   w'(x)=w(x)\,\frac{1+r(x)/8}{1+h/8}.
\]
Isomorphisms preserve the list as a whole, so they also preserve the new distribution.

\smallskip\noindent
\emph{The number of updates.}
To bound the number of steps, we look at how the weights of the atoms in~$H$ change.
Each listed pair misses at least~$\beta$ of the mass of~$\nu$, so~$\sum_x\nu(x)r(x)\ge\beta$.
Consider the average logarithm
\[
                 \Phi(w)=\sum_{x\in X}\nu(x)\log w(x),
\]
where the logarithms are natural.
It starts at~$-\log|X|$ and is always at most zero.
By concavity we have~$\log(1+t/8)\ge t\log(9/8)$ for~$0\le t\le1$.
Hence at each update we have
\begin{align*}
 \Phi(w')-\Phi(w)
   &=\sum_x\nu(x)\log(1+r(x)/8)-\log(1+h/8)\\
   &\ge\beta\log(9/8)-h/8
    \ge\beta/128 .
\end{align*}
For the last inequality we used~$\log(9/8)\ge1/8-1/128$ and~$h<7\beta/8$.
Thus we make at most~$128\beta^{-1}\log|X|$ updates.

All computations can be done with integers.
We start with weight one at every atom of~$X$.
If the list has~$J$ entries, we multiply the integer at~$x$ by~$8J+Jr(x)$.
Dividing by the sum of the new integers gives exactly~$w'$.
As each update adds only~$O(k^2)$ bits per atom, all steps together take time~$\cost$.

\smallskip\noindent
\emph{Rounding the weights.}
At termination we need a bound for every pair.
By optimality in~\eqref{eq:weight-pairs}, each listed pair misses at most~$2k\eta$ more mass than any given pair, since every small side has order at most~$k$.
Averaging over the list, we see that every pair misses mass at least~$h-2k\eta\ge13\beta/16$.

Later we shall count cuts of prescribed mass, so we would like a small common denominator.
Put
\[
        b_x=\lceil 4|X|w(x)\rceil,\qquad
        B=\sum_{x\in X}b_x,\qquad \mu(x)=b_x/B .
\]
As~$B\le 5|X|\le5n$, every set keeps at least~$4/5$ of its old mass.
In particular, every pair misses mass at least~$\beta/2$.
\end{proof}

\paragraph{An example.}
Take a cycle of length five and~195 isolated vertices.
We start with singleton atoms, all active.
Here~$k=p=2$ and the tangle points to the cycle.
Indeed, a cut separating two vertices of the cycle from the other three has rank two.
The small sides are precisely the sets containing at most one cycle vertex.

The size tie break puts all isolated vertices on both small sides.
As~$1/200>\eta=1/1536$, the twenty ordered choices of two distinct cycle vertices all give an optimum at the first step.
Each cycle vertex is missed by three fifths of these pairs, and every isolate is covered.
Thus each update multiplies the weight ratio of a cycle vertex to an isolate by~$1+3/40$.
All twenty choices stay optimal.
After~$t$ updates this ratio is~$u=(43/40)^t$, so~$h=3u/(195+5u)$ first reaches~$7\beta/8$ after~19 updates.
In this way we increase the mass left outside each of the twenty optimal pairs while treating all five cycle vertices alike.

\subsection{Two or three small sides}

We can now carry out the plan from the beginning of the section, following the choice of sides in~\cite[Section~6.2]{hex}.
Let~$\mu$ be the distribution of Lemma~\ref{lem:weights}.
For now, let~$\epsilon$ be any positive rational less than one with~$\log(1/\epsilon)=O(k)$ and with~$O(k)$ bits.
We shall specify it at the beginning of Section~\ref{sec:metric}.
Put
\[
              \delta=\frac{1}{2\cdot4^p},
              \qquad \eta=\frac{\delta\epsilon}{4k}.
\]
In particular we have~$\log(1/\eta)=O(k)$.

We try every pair~$S,T$ on the first list of Lemma~\ref{lem:penalty} for~$\mu$ and this choice of~$\eta$.
Write~$U=S\cup T$.
By the choice of~$\mu$ and the optimality of the pair, respectively,
\begin{equation}\label{eq:outside}
       \mu(X\setminus U)\ge\delta,\qquad
       \mu(S'\cup T')\le\mu(U)+2k\eta
\end{equation}
for any two small sides~$S',T'$.
We split~$X$ first by~$S$ and then by~$T$, omitting empty parts.
Every part inside~$U$ is weak.
Only~$Y=X\setminus U$ remains to be considered.
It is nonempty, and its order is at most~$3k$, as each split adds at most~$k$ to the order by~\eqref{eq:sub} and~\eqref{eq:posi}.

We ask how much more mass a third small side can cover, using the second list of Lemma~\ref{lem:penalty} for~$U$.
If the maximum of~$\mu(R\setminus U)-\eta\lambda(R)$ exceeds~$2k\eta$, we try every~$R$ on this list and split~$Y$ by~$R$.
The part inside~$R$ is weak, and the complement of~$Y\setminus R$ contains~$U\cup R$.
Its mass exceeds~$\mu(U)+2k\eta$, so by~\eqref{eq:outside} two small sides cannot cover it.
Thus every nonempty part is suitable, and all orders are at most~$4k$.

Otherwise every small side~$R$ satisfies~$\mu(R\setminus U)\le2k\eta+\eta\lambda(R)\le3k\eta$.
If we restrict~$\mu$ to~$Y$ and normalize, the resulting distribution~$\mu'$ therefore satisfies
\[
        \mu'(R)=\frac{\mu(Y\cap R)}{\mu(Y)}
            \le\frac{3k\eta}{\delta}=\frac34\epsilon<\epsilon .
\]
Its common denominator is the sum of the integers~$b_x$ over~$Y$, hence at most~$5n$.
We pass~$Y$ with this distribution to the next section, also when~$Y=X$.

By Lemma~\ref{lem:penalty} the total cost of listing the pairs and the third sides is~$\cost$.
We make these choices only once in a terminal call, before starting the recursion on suitable sets.

\section{When all small sides have little mass}\label{sec:metric}

We write~$X$ for the remaining set of active atoms and~$\mu$ for its normalized distribution.
Recall that~$\lambda(X)\le3k$ and that every small side has mass less than~$\epsilon$.
This gives us a useful test for suitability.
If we leave mass at least~$2\epsilon$ outside a piece, then two small sides cannot cover its complement, and the piece is suitable.

A balanced cut of small order would therefore do very well.
There may, however, be too many such cuts to try them all.
Following~\cite[Sections~6.3--6.4]{hex}, we use all of them together to define a distance on the atoms.
If a ball of small radius has enough mass, we can split along a slightly larger ball.
Otherwise, the distances will help us find a matrix that agrees with the adjacency matrix between many small pieces.
We shall then obtain a split with bounded unions.
We give the details for our distribution~$\mu$, which may give very different weights to different atoms.

We now fix the constants used in this argument.
We take
\[
       a=\frac1{256},\qquad D=2^{(2k+2)/a},\qquad
       L=D(D+1),\qquad \epsilon=L^{-5}.
\]
Here~$a$ is our unit of distance, and~$L$ will bound the number of different rows of the new matrix.
The precise values are of little importance.
We use~$L>\max\{k,8+4/a\}$ and~$\log L=O(k)$, so this choice of~$\epsilon$ meets the requirements of Section~\ref{sec:initial}.

If an atom~$x\in X$ has mass greater than~$1/(6k)$, we try each such atom as a singleton part.
As~$\epsilon<1/(6k)$, no small side contains~$x$.
Hence the remaining set~$X\setminus\{x\}$ is suitable, and its order is at most~$4k$ by~\eqref{eq:posi}.
We already have the table for~$x$.

\subsection{Distances from all balanced cuts}

We may now assume that every atom has mass at most~$1/(6k)$.
Let~$\mathcal C$ be the family of all sides~$S\subseteq\atoms$ with
\[
             \lambda(S)\le k
             \qquad\text{and}\qquad
             \frac16\le\mu(S)\le\frac56 .
\]
To see that~$\mathcal C$ is nonempty, we place the mass of each atom on one of its original leaves in the rank decomposition.
As in Lemma~\ref{lem:round}, we walk towards a branch of mass greater than~$1/2$ as long as there is one.
We stop at an internal node, since every leaf has mass at most~$1/6$.
The heaviest of its at most three branches has mass between~$1/3$ and~$1/2$.
We round the cut at this edge to respect all atoms.
At most~$k$ active adjustments move mass, each moves at most~$1/(6k)$, and passive adjustments move no mass.
Hence both sides keep mass at least~$1/6$.

Choose~$S$ uniformly from~$\mathcal C$.
For atoms~$x,y$ put
\[
             d(x,y)=\Pr\bigl[S\text{ separates }x
                                      \text{ and }y\bigr].
\]
This is a pseudometric, since every cut separating two atoms separates at least one of them from any third atom.
We give original vertices the distances of their atoms.
We write~$B_t(x)$ for the closed ball of radius~$t$ about~$x$.

The algorithm computes these probabilities exactly.
We count the members of~$\mathcal C$, and for each pair of atoms we count those that separate them.
Lemma~\ref{lem:queries} applies with prescribed membership bits for the two atoms and one integer counter for mass, since the common denominator is at most~$5n$.
In particular, the distances are invariant.

\paragraph{Finding a ball of small order.}
Two independent atoms drawn according to~$\mu$ are separated by any fixed cut in~$\mathcal C$ with probability at least~$2\cdot(1/6)\cdot(5/6)=5/18$.
Their expected distance is therefore at least~$5/18$.
By the triangle inequality, for every center~$x$ the mean of~$g(y)=d(x,y)$ under~$\mu$ is at least~$5/36>1/8$.
Thus every ball of radius at most~$16a=1/16$ leaves mass greater than~$1/16$ outside, since~$g(y)\le1$ everywhere.

The average order of the balls about~$x$ satisfies
\begin{equation}\label{eq:balls}
                  \int_0^1\lambda(B_t(x))\,dt\le k .
\end{equation}
To see this, list the atoms in decreasing order of~$g$, breaking ties arbitrarily.
Let~$\Delta_y$ denote the change in~$\lambda$ when we add~$y$ to the preceding atoms.
By submodularity we have~$\sum_{y\in A}\Delta_y\le\lambda(A)$ for every set~$A$, since adding only the atoms of~$A$ can only increase their individual contributions.
Equality holds for every prefix, in particular for~$\{y:g(y)>t\}$.
Now let~$S_x$ be the side of the sampled cut that misses~$x$.
Each atom~$y$ belongs to~$S_x$ with probability~$g(y)$.
By symmetry of~$\lambda$ we obtain
\[
 \int_0^1\lambda(B_t(x))\,dt
   = \int_0^1\sum_{y:\,g(y)>t} \Delta_y\,dt
   = \sum_y \Delta_y g(y)
   = \mathbb E\sum_{y\in S_x}\Delta_y
   \le \mathbb E\lambda(S_x)\le k .
\]

Suppose that some ball~$B_{8a}(x)$ has mass greater than~$2\epsilon$.
For every radius between~$8a$ and~$16a$, both the ball about~$x$ and its complement have mass greater than~$2\epsilon$.
By~\eqref{eq:balls} some radius in this interval gives a ball of order at most~$k/(8a)=32k$.
We try all distinct balls in this range of radii with the stated mass and order bounds, over all centers.
There are at most~$n(n+1)$ choices, as a ball changes only when the radius reaches a distance from its center.
We intersect both sides of each cut with~$X$.
The two parts are suitable by the mass bound, and both have order at most~$35k$ by~\eqref{eq:sub}.
This finishes the construction in this case.

\subsection{Predicting entries at a distance}\label{sec:far}

We are left with the case in which every ball of radius~$8a$ has mass at most~$2\epsilon$.
It would help us if edges joined only nearby atoms.
We shall arrange this for most atoms by adding a matrix~$P$ to~$M$ over~$\F$.
For distant vertices we would like to predict their adjacency from a small amount of information at each endpoint, and to put that prediction in~$P$.

The following lemma of~\cite[Lemma~6.3]{hex} gives us this information.
The idea is to split rows whenever they disagree on a column far from both of them.
A sequence of such splits gives a triangular matrix after a correction of rank at most one.
Comparing its rank with the expected cut rank will bound the length of the sequence.
We then group the rows in an invariant way, allowing a few balls of exceptional indices.

\begin{lemma}\label{lem:far}
Let~$A$ be a symmetric binary matrix with index set~$I$.
Let~$d$ give the separation probabilities of a distribution on cuts of~$I$ of expected cut rank at most~$r$ in~$A$.
For~$\alpha>0$, call~$x,y$ \emph{far} if~$d(x,y)\ge\alpha$, and put~$D=2^{\lfloor(2r+2)/\alpha\rfloor}$.

Given~$A$ and the comparisons of the distances with~$\alpha$, we can compute, invariantly and in polynomial time, a partition of~$I$ into at most~$D$ classes, a set~$B$ covered by at most~$4D$ balls of radius~$2\alpha$, and for each~$x\in I\setminus B$ a binary vector~$v_x$ indexed by the classes.
Writing~$\cl(y)$ for the class of~$y$, we have
\[
              A_{xy}=v_x[\cl(y)]
              \qquad\text{if }x\notin B
                        \text{ and }d(x,y)\ge\alpha .
\]
There are at most~$D$ different vectors.
Two rows agreeing on every column far from both belong to the same class and, if both are outside~$B$, have the same vector.
\end{lemma}

\begin{proof}
\emph{Bounding the number of row types.}
Starting with all rows, we split a set of rows according to their entries in a column~$y$ whenever two rows in the set are far from~$y$ and disagree there.
We continue on both parts as long as possible.
We call the sets at the leaves of this binary tree \emph{types}.
Rows of one type agree on every column far from both.

Consider a path of length~$\ell$ from the root to a leaf.
At step~$i$, let~$y_i$ be the column used and~$b_i$ the bit of the branch we follow.
Among the rows we leave behind, choose a row~$x_i$ far from~$y_i$.
Then~$A_{x_i y_i}\ne b_i$, whereas~$A_{x_i y_j}=b_j$ for~$j<i$.
Hence the matrix
\[
                      (A_{x_i y_j}+b_j)_{i,j=1}^{\ell}
\]
is upper triangular with ones on the diagonal.
Every principal submatrix has full rank.
Subtracting the same vector from every row decreases the rank by at most one, so for any set~$J$ of indices we have~$\rk\bigl((A_{x_i y_j})_{i,j\in J}\bigr)\ge |J|-1$.

For a cut of rank~$q$, consider the indices~$i$ for which the cut separates~$x_i$ from~$y_i$.
Group them by which side contains~$x_i$.
For either group the corresponding submatrix lies in the cut matrix or its transpose, so the group has at most~$q+1$ members.
Taking expectations gives~$\alpha\ell\le2r+2$, since each pair is far.
Thus the tree has at most~$D$ leaves.

\smallskip\noindent
\emph{Choosing the classes.}
We join two rows when they agree on every column far from both, and take the connected components of this graph as our classes.
Every type lies in one class, so there are at most~$D$ classes.
Agreement need not pass along a path if some intermediate row is close to the column under consideration.
Let~$B_0$ consist of the columns on which two rows of one class, both far from the column, disagree.

To cover~$B_0$, identify the rows of each type in the graph and take a spanning forest of the resulting graph on types.
For each forest edge choose two joined rows witnessing this edge.
There are at most~$2D$ chosen rows.
A column outside the balls of radius~$\alpha$ about these rows is far from all of them.
At such a column, agreement passes along every path in the forest.
Indeed, the two witnesses of each edge agree, and within a type all rows far from the column agree.
Thus the balls cover~$B_0$.

\smallskip\noindent
\emph{Reading the vectors.}
For each class covered by two balls of radius~$\alpha$, we add to~$B_0$ all indices at distance at most~$\alpha$ from some member of the class.
By the triangle inequality, two balls of radius~$2\alpha$ cover the added indices for this class.
Thus at most~$4D$ balls of radius~$2\alpha$ cover the resulting set~$B$.

For any~$x,x'\notin B$, every class has a member far from both.
Indeed, for the classes considered in the enlargement every member is far from both, and for each remaining class the two balls of radius~$\alpha$ about~$x,x'$ fail to cover it.
This also holds for~$x=x'$.

We can now read the value of~$v_x$ at a class from any member of that class far from~$x$.
By symmetry and~$x\notin B_0$ the value is well defined.
If~$x,x'$ agree on their common far columns, we may read both vectors at the same member of each class, so the vectors agree.
In particular there is at most one vector per type, hence at most~$D$ vectors.

The algorithm uses only the graph of agreeing rows, its classes, the exceptional sets and the vectors.
We can test coverage by two balls by trying all pairs of centers.
All these operations are invariant and take polynomial time.
The tree of types and the spanning forest served only to prove the bounds.
\end{proof}

\subsection{Small components after a matrix correction}
\label{sec:components}

We apply Lemma~\ref{lem:far} to the original vertices, taking~$A=M$, distance threshold~$\alpha=a$ and rank bound~$r=k$.
The cuts are obtained by expanding the atoms on the two sides of a cut sampled from~$\mathcal C$, so the bound~$D$ is the one fixed at the beginning of this section.

For a pair of vertices~$x,y$, each endpoint outside~$B$ gives a prediction for~$M_{xy}$, namely~$v_x[\cl(y)]$ or~$v_y[\cl(x)]$.
If there is at least one prediction and all available predictions agree, we put their common value in~$P_{xy}$.
In all other cases we put zero.
We use the same rule on the diagonal.
Thus~$P$ is symmetric, and a row is determined by the class of its vertex and its vector, with one extra possibility for a missing vector.
In particular the matrix~$P$ has at most~$D(D+1)=L$ different rows.

Put~$Q=M+P$.
For a far pair we have~$Q_{xy}=0$ as soon as one endpoint is outside~$B$.
We form a graph on~$\atoms$ by joining distinct atoms whenever their block in~$Q$ contains a one.
We call its connected components \emph{residual components}.
Between different components the matrices~$M$ and~$P$ agree.

\paragraph{Bounding the mass of a component.}
We claim that every residual component has mass at most~$L^{-3}$.
The idea is that a large component would contain many paths far apart from one another.
Each path has a good chance of crossing a sampled cut, and paths far apart contribute independent rows to the cut matrix of~$Q$.

Suppose that a component~$C$ has mass greater than~$L^{-3}$.
Take the at most~$4D$ centers covering~$B$ by balls of radius~$2a$, and replace each center by its atom.
Outside the balls of radius~$8a$ about these centers, take a maximal set~$Z$ of atoms in~$C$ at pairwise distances greater than~$8a$.
By maximality, the balls of radius~$8a$ about the centers and the atoms in~$Z$ cover~$C$.
Hence
\[
                        \mu(C)\le 2\epsilon(4D+|Z|).
\]

For each~$z\in Z$ we follow a path in~$C$ from~$z$ until we first reach an atom at distance at least~$a$ from~$z$.
Such a path exists, since the ball~$B_a(z)$ has mass at most~$2\epsilon<L^{-3}$.
Every step, including the last, starts within distance~$a$ of~$z$, so the starting atom contains no vertex of~$B$.
The step therefore has length less than~$a$, by the definition of~$Q$.
It follows that the whole path lies in~$B_{2a}(z)$, and all its atoms avoid~$B$.
Moreover, atoms on different paths have distance greater than~$4a$.
Thus all entries of~$Q$ between different paths are zero.

Whenever a sampled cut separates the ends of one of these paths, we choose an edge along the path crossing the cut.
In its block of~$Q$ we choose an entry~$Q_{xy}=1$, with the row on the sampled side and the column on the other side.
The chosen rows and columns form an identity matrix when we order them by their paths, as illustrated in Figure~\ref{fig:residual-paths}.

\begin{center}
\begin{minipage}{\linewidth}
\captionsetup{type=figure}
\centering
\begin{tikzpicture}[font=\small,draw=ink,text=ink,
    point/.style={circle,fill=ink,inner sep=1.6pt},
    pick/.style={circle,fill=rust,inner sep=1.8pt}]
  \foreach \i/\u in {1/0,2/3.95,3/7.9}{
    \begin{scope}[shift={(\u,0)}]
      \draw[fill=pale,draw=teal!70] (0,0) circle (.95);
      \draw[teal,line width=1pt] (0,0) -- (.26,.24);
      \draw[rust,line width=1.4pt] (.26,.24) -- (.12,.68);
      \node[point,label=below left:{$z_{\i}$}] at (0,0) {};
      \node[pick] at (.26,.24) {};
      \node[pick] at (.12,.68) {};
      \node[anchor=west,inner sep=1pt] at (.38,.12) {$x_{\i}$};
      \node[anchor=east,inner sep=1pt] at (.02,.68) {$y_{\i}$};
    \end{scope}
  }
  \draw[ink,densely dashed] (-1.25,.45) -- (9.1,.45);
  \node[anchor=east] at (-1.08,.12) {$S$};
  \node[anchor=east] at (-1.08,.78) {$\overline S$};
  \draw[-{Latex[length=2mm]},teal,thick] (9.2,0) -- (9.85,0);
  \node at (11.2,.82) {$(Q_{x_i y_j})_{i,j}$};
  \node at (11.2,-.2) {$\begin{pmatrix}
      \textcolor{rust}{1}&0&0\\0&\textcolor{rust}{1}&0\\
      0&0&\textcolor{rust}{1}
    \end{pmatrix}$};
\end{tikzpicture}

\caption{The circles indicate the balls~$B_{2a}(z_i)$.
A crossing edge on each path gives a pair of vertices~$x_i,y_i$ with~$Q_{x_i y_i}=1$.
Different paths give the off-diagonal zeros.}
\label{fig:residual-paths}
\end{minipage}
\end{center}

Every sampled cut has rank at most~$k+L$ in~$Q$, as its rank in~$M$ is at most~$k$ and~$\rk P\le L$.
Each path has its ends separated with probability at least~$a$.
Taking expectations gives~$a|Z|\le k+L$, and hence
\[
       \mu(C)\le 2\epsilon\bigl(4D+(k+L)/a\bigr)
          \le (8+4/a)\epsilon L < \epsilon L^2=L^{-3},
\]
a contradiction.

\subsection{Finding components whose rows span a small space}
\label{sec:columns}

We would like to take the residual components as the parts of our split.
Across any union of components, the entries of~$M$ agree with those of~$P$.
So far this only gives an order bound of~$L$, which is exponential in~$k$.
Fortunately we need only a collection of components of sufficient mass whose rows together span a space of small dimension.
We can then put all remaining components in one part.

The following argument is based on~\cite[Lemma~6.4]{hex}.
We mark a basis of columns in the original rank decomposition.
Between the marks we shall find a piece with only two boundary edges.
Its rows towards the marks have rank at most~$2k$ in~$M$.
To transfer this bound to~$P$, we shall discard a few components, taking care also of atoms split by edges of the original tree.

\begin{lemma}\label{lem:columns}
There is a collection of residual components of total mass at least~$1/(10L)$ such that all rows of~$P$ indexed by vertices in these components lie in the span of at most~$2k$ rows of~$P$.
\end{lemma}

\begin{proof}
We mark the leaves corresponding to a basis of the columns of~$P$.
There are at most~$L$ marks.
If there are none, we take all components and the zero space.
Otherwise we delete at most~$4L$ edges of the tree to isolate the marks, in such a way that each piece containing unmarked leaves has at most two boundary edges.

For one mark we delete its incident edge.
For at least two marks, consider the minimal subtree connecting them.
We delete the edges at the marked leaves and all edges of this subtree incident to its branch vertices.
There are at most~$L-2$ branch vertices, each of degree three.
The remaining portions of the connecting subtree away from the isolated marks and branch vertices are paths, possibly consisting of a single node.
Each such path, together with the subtrees attached to it, has at most two boundary edges, as in Figure~\ref{fig:column-tree}.

\begin{center}
\begin{minipage}{\linewidth}
\captionsetup{type=figure}
\centering
\begin{tikzpicture}[font=\small,text=ink,draw=ink,
    cut/.style={rust,dashed,line width=.9pt},
    tree/.style={teal,line width=1pt},
    branch/.style={circle,fill=ink,inner sep=1.5pt},
    leaf/.style={circle,draw=ink,fill=white,inner sep=1.8pt},
    basisleaf/.style={rectangle,draw=rust,fill=rust,inner sep=2.2pt}]
  \fill[pale,rounded corners=5pt] (-2.56,-1.62) rectangle (2.56,1.62);
  \foreach \s in {-1,1}{
    \draw[cut] (\s*3.6,0) -- (\s*2.2,0);
    \foreach \t in {-1,1}{
      \draw[cut] (\s*3.6,0) -- (\s*4.75,\t*.75) -- (\s*5.95,\t*1.45);
      \draw[ink] (\s*4.75,\t*.75) -- (\s*5.95,\t*.52);
      \node[branch] at (\s*4.75,\t*.75) {};
      \node[leaf] at (\s*5.95,\t*.52) {};
      \node[basisleaf] at (\s*5.95,\t*1.45) {};
    }
    \node[branch] at (\s*3.6,0) {};
  }
  \draw[tree] (-2.2,0) -- (2.2,0);
  \foreach \s in {-1,1}{
    \draw[tree] (\s*2.2,0) -- (\s*2.2,-\s*.98);
    \draw[tree] (\s*.7,0) -- (\s*.7,-\s*.7);
    \foreach \u in {.15,1.25}{
      \draw[tree] (\s*.7,-\s*.7) -- (\s*\u,-\s*1.36);
      \node[leaf] at (\s*\u,-\s*1.36) {};
    }
    \node[leaf] at (\s*2.2,-\s*.98) {};
    \node[branch] at (\s*2.2,0) {};
    \node[branch] at (\s*.7,0) {};
    \node[branch] at (\s*.7,-\s*.7) {};
  }
  \node[above] at (-2.94,0) {$e_1$};
  \node[above] at (2.94,0) {$e_2$};
  \node[teal] at (1.25,.84) {$W$};
\end{tikzpicture}

\caption{The squares mark the basis columns.
We delete the dashed edges.
Every path from the shaded piece~$W$ to a marked leaf leaves~$W$ through~$e_1$ or~$e_2$.}
\label{fig:column-tree}
\end{minipage}
\end{center}

We next bound the number of residual components split by one deleted edge.
By Lemma~\ref{lem:round}, the edge splits at most~$k$ active atoms and possibly the passive atom, accounting for at most~$k+1$ components.
Every other split component has whole atoms on both sides of the edge.
By connectedness there is an entry~$Q_{xy}=1$ between two such atoms on opposite sides.
One entry per component again gives an identity submatrix, since~$Q$ vanishes between components.
The cut has rank at most~$k+L$ in~$Q$.
Altogether the edge therefore splits at most~$2k+L+1$ components.

We discard all components split by a deleted edge and all components containing a marked vertex.
As each component has mass at most~$L^{-3}$, we lose mass at most
\[
             \bigl(4L(2k+L+1)+L\bigr)L^{-3}
                  \le 17/L<1/2 .
\]
There are at most~$4L+1$ pieces of the tree, and every surviving component lies wholly in one piece.
Hence some piece~$W$ contains surviving components of total mass at least~$1/(10L)$.

Let~$J$ index the marked columns and let~$I$ be the set of original vertices in these surviving components in~$W$.
Every marked vertex belongs to a different component from every vertex of~$I$, so~$P[I,J]=M[I,J]$.
We group the marks according to the first edge through which the path from~$W$ to the mark leaves~$W$.
For each of the at most two groups, the corresponding columns of~$M[I,J]$ form a submatrix of a cut matrix of rank at most~$k$.
Thus~$\rk P[I,J]\le2k$.
As the columns in~$J$ span all columns of~$P$, the full rows indexed by~$I$ also have rank at most~$2k$.
Taking a basis among these rows proves the lemma.
\end{proof}

\paragraph{Choosing the split.}
The marked leaves and the tree piece in the proof may depend on arbitrary choices.
To obtain an invariant family, we enumerate all spans of at most~$2k$ distinct rows of~$P$, including the zero space.
There are at most~$(L+1)^{2k}=2^{O(k^2)}$ candidates.
For each span we select every residual component for which all rows of its vertices lie in the span.
By Lemma~\ref{lem:columns}, for at least one choice the selected components have total mass at least~$1/(10L)$.
Let us see why this suffices.

Each selected component forms a part, and all other components together form one further part if there are any.
For any union of parts, one side of the cut consists entirely of selected components.
Across the cut~$M$ agrees with~$P$, so the cut has order at most~$2k$.
The complement of a selected part has mass at least~$1-L^{-3}$, and the complement of the remaining part has mass at least~$1/(10L)$.
Both bounds exceed~$2\epsilon$.

Finally we intersect the parts with~$X$ and omit empty intersections.
All mass lies on~$X$, so we obtain a proper split into suitable sets.
Every internal cut matrix for a union of the new parts is a submatrix of the corresponding cut matrix before intersection.
Thus all internal ranks are at most~$2k$, and the exterior of~$X$ adds at most~$3k$ to the order of each child.
We can now apply Lemma~\ref{lem:rwportminor} and continue with the recursion of Section~\ref{sec:suitable}, just as in the case of a ball of large mass.

\paragraph{Which choices do we try?}
It is useful to separate the argument that a good split exists from the rule that we use to find one.
We give the precise rule here, since it is also the one used in the formal proof.

For each optimal pair from Section~\ref{sec:initial}, let us write~$Y$ again for the set left after removing the two small sides.
We try every optimal third side, every singleton in~$Y$, and every closed ball with center an atom and radius the distance to another atom or to the center itself.
In addition we try all the row spans described above.
For the last two searches we use the family~$\mathcal C$ for the distribution restricted to~$Y$ and normalized.
If~$\mathcal C$ is empty, we take all distances and the correction matrix to be zero.

We intersect the resulting parts with~$Y$.
We keep a choice if each part with at least two atoms is suitable and has order at most~$35k$.
Empty parts need no work, and for singletons we already have the tables.
We test suitability as at the beginning of Section~\ref{sec:initial}.
For the row spans the bound~$2k$ on internal cuts follows from the span alone, even when the mass estimates do not apply.
We use the same rule for joining the parts of a row split even if there is only one part.
In every case we now work on suitable sets or singletons, so we never repeat the search for a pair on a remaining part.

The mass estimates show that at least one choice passes these tests.
The additional choices cause no difficulty.
We still have at most~$n^2$ balls and~$(L+1)^{2k}$ row tuples per pair, since the bound on the number of rows only uses the prediction lemma.
All the tests are preserved by isomorphisms.
We take the least result for each basis over all choices that pass.

\section{Putting the arguments together}\label{sec:assembly}

Let us return to the question from the introduction.
We started with an arbitrary rank decomposition, and several times in the proof we made choices on this tree.
We first explain why these choices do not affect the numbered graph we obtain.
We then count how often we have to construct a table.
Finally we show how to recover all labelings from an algorithm that gives us just the numbered graph.

\begin{proof}[Proof of Theorem~\ref{main}]
We first compute the rank-width~$k$ of~$G$ and an optimal rank decomposition as described in Appendix~\ref{sec:width}.
Isomorphic inputs give the same value of~$k$, although the decompositions may differ.

\smallskip\noindent
\emph{The numbered graph.}
We start with a table for each vertex and apply the recursion of Section~\ref{sec:hierarchy}.
At each step we contract all minimal distinguishing sides that avoid the passive atom.
These sides are determined by the tangles.
The trees and the witnesses used to find them do not enter their definition.

In a terminal call we are given the tables of all active atoms.
If the active set is suitable, we apply Section~\ref{sec:suitable}.
Otherwise we use Sections~\ref{sec:initial} and~\ref{sec:metric} to divide it into suitable sets and pieces for which we can compute the table directly.
Whenever there is a choice, we have specified a family of choices that is carried to the corresponding family by every isomorphism.
For example, in the distance argument we used an arbitrary tree to show that some collection of components has the required properties.
The search tries all spans of at most~$2k$ rows and checks the resulting pieces directly.
The tree used to prove existence plays no part in this test.

It follows by induction, using the rules of Section~\ref{sec:states}, that the entries of the tables agree for corresponding bases.
At the very last step we have a table for the whole vertex set.
There are no columns outside this set, so there is just one entry and all port words are empty.
On deleting these words we obtain a copy of~$G$ on~$[n]$, and the copies obtained from isomorphic inputs are identical.

\smallskip\noindent
\emph{The running time.}
All the orders at which we construct tables are~$O(k)$.
This includes the intermediate sets formed when we apply a test, since we bring the order back down to~$3k$ before the next test.
Thus a table has at most~$2^{O(k^2)}$ entries.
Each entry describes just one numbered graph with colors and binary words.

Let us count the work from the inside out.
\begin{enumerate}
\item Within a suitable set we make recursive calls on the parts of a \emph{single} proper partition.
Even when different orders of the tests give different trees, Lemma~\ref{lem:sweep} allows us to use the same tables at the leaves of all these trees.
Consequently the recursion has fewer than~$2n$ nodes, and at each node the work apart from the recursive calls takes time~$\cost$.
\item To reach the suitable sets we try at most one pair of small sides and one further small side in each alternative.
We use the distance argument at most once per alternative.
There are at most~$\cost$ alternatives altogether in a terminal call.
In particular, although the matrix~$P$ of Section~\ref{sec:components} may have~$L=2^{O(k)}$ distinct rows, we need only try spans of at most~$2k$ of them.
We can therefore afford to solve the suitable sets afresh for each alternative.
\item The recursion on tangles has only linearly many calls.
Once we have computed the table inside a distinguishing side, we use it for the corresponding atom in the central problem.
No choice made in the central problem requires us to solve the problem inside the side a second time.
\end{enumerate}
Thus we multiply only a fixed number of factors of the form~$\cost$.
The arithmetic also fits this bound.
A count of tuples of a fixed number of cuts has~$O(n)$ bits.
After rounding, the common denominator for the masses is at most~$5n$.
Before rounding we use the larger integers only for optimization, as explained in Section~\ref{sec:weights}.
This proves the running time claimed for the canonical form.

\smallskip\noindent
\emph{The labelings.}
Suppose we want to know whether a partial matching of vertices of two graphs extends to an isomorphism.
Give the matched pairs distinct positive indices, the same at both ends of a pair, and give index zero to all unmatched vertices.
Replace each color by the pair consisting of the old color and the new index.
The two resulting canonical forms agree if and only if the matching extends.
In this way we can find an isomorphism from~$G$ to its canonical form by matching one more vertex at a time, always keeping a matching that extends.

To obtain generators of~$\Aut(G)$, take two copies of~$G$ and fix any listing~$v_1,\ldots,v_n$ of its vertices.
For each~$i$ find one automorphism for every possible image of~$v_i$ among automorphisms fixing~$v_1,\ldots,v_{i-1}$ pointwise.
We can do this by the same matching procedure.
To see that the resulting automorphisms generate the group, take any automorphism fixing the first~$i-1$ vertices.
Compose it on the left with the inverse of our chosen automorphism with the same image of~$v_i$.
The result fixes the first~$i$ vertices.
Repeating this operation leaves us with the identity.

We have made only polynomially many calls on graphs whose underlying uncolored graphs have not changed.
Hence the same time bound holds for finding all labelings.
\end{proof}

\subsection{Can we use smaller tables?}

There is a simple example where our choice of names for the ports leads to a large table.
Take a set~$B$ of~$k$ vertices and, for each subset of~$B$, add one vertex having precisely this subset as its neighborhood.
There are no edges within either side.
Every cut has rank at most~$k$.
Indeed, each vertex of~$B$ accounts for one row or one column, and together these cover all nonzero entries.
At the cut separating~$B$ from the new vertices, all binary rows of length~$k$ occur.
The number of ordered bases among them is
\[
                 \prod_{i=0}^{k-1}(2^k-2^i)=2^{\Theta(k^2)}.
\]
Thus even at a single cut the table of Section~\ref{sec:states} can have this many indices.
In the example we can of course describe the set of rows very briefly.
Can we also give a short description of how the numbered graphs depend on the basis?
In particular, can we canonize graphs of rank-width~$k$ in time~\mbox{$2^{o(k^2)}n^{O(1)}$}?
A natural goal would be to match the running time of~\mbox{$2^{O(k\log k)}n^{O(1)}$} reported for isomorphism testing in~\cite{hex2}.

\section*{Use of artificial intelligence and formal verification}

We used OpenAI's ChatGPT in developing the results of this paper.
We also used Codex to write the formal proofs in Lean~4~\cite{lean} with the mathematical library Mathlib~\cite{mathlib}.

The accompanying Lean project proves that the algorithm gives a canonical copy and all isomorphisms to this copy.
It also bounds the number of high-level operations by~$\cost$.
For example, the proof counts how often we join a family of children and how many queries we make when listing optimal cuts.
The cost of carrying out an individual join or query is analyzed in the paper.
The formal proof takes the invariant prediction guarantee of Lemma~\ref{lem:far} as a hypothesis.
The \href{https://github.com/sebastian-siebertz/rankwidth-canonization/blob/main/Verification.md}{proof guide} accompanying the sources describes the precise cost model and assumptions.

\clearpage
\appendix
\section{Cut queries, tangles and a first tree}\label{sec:queries}

We give the algorithms used in Lemma~\ref{lem:queries} and show how to find the first rank decomposition.
Let~$E$ be a partition of the vertex set into~$h$ atoms and let~$\lambda(X)=\rho(\bigcup X)$ for~$X\subseteq E$.
We may process the atoms in any order.
The trees and witnesses we find may depend on this order, but the counts, the optimal values and the families of solutions to our queries are independent of it.

We begin with two ways of finding cuts.
For a minimum cut with prescribed atoms on either side we need only submodularity.
To count cuts we use a branch tree of width~$w=O(k)$.
We then explain how to describe a tangle by a short list of sets and how to find these lists.
The idea is to split the problem until at most~$3^{w+1}$ atoms remain.
At this point we can afford a search taking time~$h^{O(p)}n^{O(1)}$ for tangles of order~$p\le k+1$.
Finally, the same splitting procedure and a part of the same search will give us the first tree.

\subsection{Finding a minimum cut}\label{sec:sfm}

For disjoint sets~$P,Q\subseteq E$ we call a set~$Z$ with~$P\subseteq Z\subseteq E\setminus Q$ a \emph{separator} of~$P$ from~$Q$.
Among all separators of minimum order there is a least and a greatest one by inclusion.
Indeed, the intersection and the union of two minimum separators are again minimum separators by submodularity.
Thus we can find the least one by minimizing~$(h+1)\lambda(Z)+|Z|$, and the greatest one by minimizing~$(h+1)\lambda(Z)-|Z|$.
Fixing the elements of~$P$ and~$Q$ preserves submodularity on the remaining elements.

For completeness we give an elementary version of the projected subgradient method for the Lov\'asz extension~\cite{lovasz,bach}.
We can carry out the whole computation with integers.
Let~$f$ be an integer-valued submodular function on~$h\ge 1$ elements with~$|f|\le B$ for a positive integer~$B$.
In our applications~$B$ is polynomial in~$n$.
The idea is to test the prefixes of a linear order.
Whenever we miss a minimum, the changes of~$f$ along the prefixes tell us how to move closer to a minimizer.

Put~$D=4hB^2$ and start with the zero vector~$x$ in~$\{0,\ldots,D\}^h$.
Order the elements by decreasing coordinate of~$x$ and evaluate~$f$ on all prefixes, including the empty one.
Let~$g_e$ be the increase in~$f$ when we add~$e$ to the prefix just before~$e$.
For every set~$A$ we have
\[
  g\cdot\mathbf 1_A\le f(A)-f(\varnothing),
\]
with equality on the prefixes.
Indeed, when adding only the elements of~$A$ in the same order, each increase is at least as large by submodularity.

Fix a minimizer~$A_*$ for the analysis.
The vector~$x$ is the sum of the indicators of the~$D$ prefixes~$\{e:x_e\ge i\}$ for~$1\le i\le D$, allowing repetitions.
Hence, if every prefix misses the minimum, integrality gives
\[
 g\cdot(x-D\mathbf 1_{A_*})\ge D.
\]
Replace~$x$ by~$x-g$, bringing each coordinate back to the nearest point of~$[0,D]$ if necessary.
Since~$|g_e|\le 2B$, the squared distance to~$D\mathbf 1_{A_*}$ decreases by at least~$2D-\|g\|^2\ge D$ whenever we miss the minimum.
The initial squared distance is at most~$hD^2$.
Thus it suffices to keep the best prefix seen in~$hD+1$ rounds.
This takes polynomial time in~$h,B$ and the cost of evaluating~$f$.

\subsection{Counting cuts on a branch tree}\label{sec:cutdp}

Suppose that we wish to count the sides of order at most~$b$.
We color each atom according to its membership in the side and process a branch tree from the leaves upwards, as in \cite[Lemma~5.3]{hex}.
At any node we have already seen part of the cut matrix.
To complete it later we need to remember how its rows and columns can extend to vertices outside the subtree.
The width of the tree bounds the number of extra coordinates we need for this purpose.

For one atom we try both colors directly.
Otherwise suppress degree-two vertices and root the tree by subdividing an edge.
In matrix indices we identify a set of atoms with its union.
For each subtree with leaf set~$X$, take a matrix~$B_X$ whose columns form a basis of the column space of~$M[X,V\setminus X]$.
It has at most~$w$ columns.
If~$X,Y$ are the children of~$Z$, we can compute matrices~$K,L_X,L_Y$ with
\[
 M[X,Y]=B_X K B_Y^{\mathsf T},\qquad
 B_Z|_X=B_X L_X,\qquad B_Z|_Y=B_Y L_Y .
\]
Indeed, the columns of~$M[X,Y]$ lie in the column space of~$B_X$, and by symmetry its rows lie in the row space of~$B_Y^{\mathsf T}$.
The other two identities follow by restricting the columns at~$Z$.

\paragraph{What we keep at a node.}
Let~$P,Q$ be the two color classes in~$X$.
We start with the three matrices
\[
 C=M[P,Q],\qquad U=B_X|_P,\qquad W=B_X|_Q .
\]
Apply invertible row operations to~$(C\ U)$ until its nonzero rows are independent, and delete the zero rows.
A row deleted in this way will be zero in every completion of the cut after the same operations, since every further column on~$P$ is a linear combination of the columns of~$U$.
Now do the same for~$(C^{\mathsf T}\ W)$ with the updated~$C$, thus shortening the columns of~$C$.
This preserves the rank of every completed cut.

Discard a triple as soon as~$\rk C>b$, since~$C$ already gives a lower bound on the final rank.
Otherwise the shortened matrix~$C$ has at most~$b+w$ rows and at most~$b+w$ columns.
We can therefore store the triple in~$O((b+w)^2)$ bits.

\paragraph{Combining two nodes.}
At a leaf the entire atom receives one color.
At a node with children~$X,Y$ we use their shortened triples to form
\[
 \begin{pmatrix}
 C_X& U_X K W_Y^{\mathsf T}\\
 U_Y K^{\mathsf T} W_X^{\mathsf T}& C_Y
 \end{pmatrix},\qquad
 \binom{U_X L_X}{U_Y L_Y},\qquad
 \binom{W_X L_X}{W_Y L_Y}.
\]
These are the matrices we would get by first combining the original triples and then applying the operations from both children.
We shorten once more.
At the root the rank of~$C$ is exactly the order of the chosen side.

Fixing the pivot choices in the elimination gives each admissible coloring a unique computation.
We multiply the counts of the two children and add the products giving the same triple.
There are~$2^{O((b+w)^2)}$ triples, and for~$b=O(k)$ this gives the desired time bound.

\paragraph{Several cuts and weights.}
For a fixed number of cuts we keep one triple per cut and allow only the prescribed patterns of colors at each leaf.
We can keep the partial sums of the bounded integer weights in Lemma~\ref{lem:queries} as further entries of the state.
For optimization we keep the largest sum attained at each state, using lexicographic order for a fixed number of scores.
We may clear denominators since the bit length of their product is at most the sum of their bit lengths.
The counts themselves need only~$O(h)$ bits.
Finally, at the root we may impose conditions and add penalties depending on the exact orders of the cuts.
All these operations take time~$\cost$.

\subsection{Short descriptions of tangles}

Fix an order~$p\ge 1$ and call a set \emph{low} if its order is less than~$p$.
Recall from Section~\ref{sec:tangles} that the complement of a big side is small and that every low subset of the union of two small sides is small.

To recognize a big side it suffices to find in it a set that fits into no small side.
To find a short list of such witnesses, we imagine that someone has colored the atoms with two colors and lets us ask for the color of one atom at a time.
We shall ask at most~$2p-1$ questions before one of the two colors gives us a witness.
This is the idea of~\cite[Lemma~5.1]{hex}.

\begin{lemma}\label{lem:witness}
Every tangle of order~$p\ge1$ has a list of at most~$4^p$ witnesses, each of size at most~$p$, such that a low side is big if and only if it contains a witness.
\end{lemma}
\begin{proof}
For~$F\subseteq E$ let~$r(F)$ be the minimum order of a small side containing~$F$, with value~$p$ if there is none.
For~$r(F)<p$ there is a largest such minimizer~$L(F)$.
Indeed, the intersection of two minimizers has order at least~$r(F)$, as otherwise it would be a small side of smaller order containing~$F$.
By submodularity their union has order at most~$r(F)$, so it is small and is again a minimizer.
It follows that adding any element outside~$L(F)$ to~$F$ strictly increases~$r(F)$.

Let~$F_0,F_1$ be the sets of atoms of each color seen so far.
Initially both are empty.
While both values are below~$p$, choose an atom outside~$L(F_0)\cup L(F_1)$.
Such an atom exists because two small sides cannot cover~$E$.
Ask for its color~$i$ and add it to~$F_i$.
Each answer increases one of the two values.
Within~$2p-1$ questions one value reaches~$p$, and we record the corresponding set.
It has at most~$p$ elements.

Take the list over all leaves of this binary decision tree.
Every two-coloring gives a monochromatic witness, and no small side contains a witness.
Applying this to the two sides of each low cut proves the lemma.
\end{proof}

We will use the same decision tree on a subset~$D$ of the ground set.
In place of the small sides we may use any family of low subsets of~$D$ containing the empty set, closed under taking low subsets of the union of two members, with no two members covering~$D$.
For every two-coloring of~$D$, the proof gives a monochromatic set that lies in no member of the family.

We also need to bound the number of lists we have to compute.
The following argument explains why we can count tangles by contracting sides of a cut.
To \emph{contract} a set~$B$ we replace it by one atom~$\beta$, called a marker, and evaluate orders by expanding~$\beta$ back to~$B$.
If enough of~$B$ lies on one side of a cut, we can move all of~$B$ to that side.
More precisely, for~$E=A\mathbin{\dot\cup}B=S\mathbin{\dot\cup}T$, submodularity gives
\begin{equation}\label{eq:move-marker}
 \lambda(S\cap B)\ge\lambda(B)
 \quad\Longrightarrow\quad
 \lambda(T\cap A)=\lambda(S\cup B)\le\lambda(S).
\end{equation}
If~$B$ is small and both~$S$ and~$S\cup B$ are low, then~$S\cup B$ has the same orientation as~$S$.
A big side stays big on passing to a low superset, and the low union of two small sides is small.

We shall use this observation to show that there are only linearly many tangles of any one order.
The point is that we can still tell two tangles apart after a contraction, provided they both see the contracted side as small.

\begin{lemma}\label{lem:number}
At any fixed order there are at most~$h-2$ tangles on~$h\ge3$ atoms, and at most one tangle on one or two atoms.
\end{lemma}
\begin{proof}
The cases~$h\le 2$ and~$p=0$ follow from the definition.
If we have two or more tangles, choose a cut~$(A,B)$ of least order~$j$ among all cuts distinguishing two of them.
Each side has at least two atoms.
In any division of~$B$ into two parts, one part has order at least~$j$.
Otherwise a tangle choosing~$B$ big must choose one part big, whereas a tangle choosing~$B$ small chooses both parts small.
This contradicts the choice of~$j$.

The tangles choosing~$B$ small restrict to tangles after contracting~$B$.
Indeed, the marker is small and intersections of big sides stay nonempty.
For every low cut~$(S,T)$ one of its sides, say~$S$, satisfies the premise of~\eqref{eq:move-marker} by the preceding observation.
Hence we can recover the orientation of~$S$ from that of~$S\cup B$ in the restriction.
The restriction is therefore injective.
For the other tangles we contract~$A$ instead.
Induction on the two smaller ground sets gives at most~$(|A|-1)+(|B|-1)=h-2$ tangles in total.
\end{proof}

\subsection{Splitting a large set of atoms}\label{sec:titanic}

We would like to use contractions even before we know the tangles.
For this we need a cut that works for all tangles and allows us to pass a branch tree to each of the two smaller problems.
Both properties follow from the same condition on the two sides.
We follow Korhonen and Oum~\cite[Propositions~2.4 and~4.1]{ko}.

A side~$B$ of order~$b$ is \emph{titanic} if three subsets of~$B$ of order less than~$b$ cannot cover~$B$.
We may equivalently ask that there is no partition into three such sets, allowing empty parts.
Indeed, whenever two sets overlap, by~\eqref{eq:posi} we can remove their intersection from one of them without increasing its order.

\paragraph{Finding the cut.}
Suppose~$h>3^{w+1}$.
Start at an edge of the given tree with at least~$h/3$ atoms on either side.
Such an edge exists by the argument of Lemma~\ref{lem:round} with all leaves marked.
If one side admits a partition as above, replace it by its largest part and take the new complement as the other side.
We can find such a partition by the algorithm of Section~\ref{sec:cutdp} with three cuts.
Each atom of the side must occur in exactly one of the three sets, and all other atoms must occur in none.
If the count is positive we fix one membership bit at a time, keeping the count positive.

Each step strictly lowers the order, and the size of the smaller side drops by at most a factor of three.
Hence after at most~$w$ steps we have a cut~$(A,B)$ of order~$b\le w$ with both sides titanic and each of size at least~$h/3^{w+1}>1$.

\paragraph{Where to put the marker.}
We show that any branch tree of width~$t$ on~$E$ gives a tree of width at most~$t$ on~$A\cup\{\beta\}$, where~$\beta$ stands for~$B$.
We keep~$t$ separate from~$w$ since we will later ask whether a tree of smaller width exists.

Consider a side~$X$ at an edge of the tree.
If we put~$\beta$ outside the corresponding branch, then~$X$ becomes~$X\setminus B$.
Thus whenever~$\lambda(X\setminus B)>\lambda(X)$ we require the marker to lie in that branch.
By~\eqref{eq:posi} this implies~$\lambda(B\setminus X)<b$.
Two required branches cannot be disjoint, since then the two sets left in~$B$ after removing the respective branches would cover~$B$.

All required branches therefore contain a common node~$s$.
To see this, root the tree at any internal node.
In each required branch mark its node closest to the root, and let~$s$ be a deepest marked node.
If another required branch meets the one giving~$s$ at a node~$u$, the two marks lie on the path from the root to~$u$.
Hence~$s$ lies in the other branch as well.
A single leaf can never be required, so~$s$ is internal.
If there are no requirements we take any internal node.

For every branch~$X$ incident with~$s$ we now have~$\lambda(X\setminus B)\le\lambda(X)\le t$.
The at most three sets~$X\setminus B$ cover~$A$, so one of them has order at least~$b$.
In particular~$b\le t$.
Similarly, for some incident branch~$X$ we have~$\lambda(X\cap B)\ge b$.
We may put the marker on either side of this edge, since~\eqref{eq:move-marker} also gives~$\lambda(X\cup B)\le\lambda(X)$.
Subdivide the edge and attach the marker as a leaf there.
Both halves of the edge meet the width bound, and the marker edge has order~$b$.
All other edges place the marker on the side containing~$s$.
We finish by taking the minimal subtree on the new leaf set and suppressing degree-two vertices.

By symmetry we obtain the other tree as well.
Conversely, given trees for both contractions, delete the two marker leaves and join their former neighbors.
The new edge has order~$b$ and all other edge orders stay the same.
Hence the original problem admits a tree of width at most~$t$ if and only if both smaller problems do.
The quantity~$h-2$ is positive in both subproblems and additive, so the whole recursion has linear size.

\subsection{Lifting the tangles}\label{sec:lift}

Suppose now that we have found the tangles of order~$p$ on both contractions.
We explain how to recover all tangles on~$E$, following~\cite[Lemma~5.1]{hex}.
We first describe the operation on a single cut and then carry it out on the short lists of witnesses.

Consider a tangle on~$A\cup\{\beta\}$ and a cut~$(S,T)$ of~$E$ of order~$q<p$.
We may place~$\beta$ on the side~$S$ if~$\lambda(S\cap B)\ge b$, and similarly for~$T$.
At least one placement is possible since~$B$ is titanic.
Placing~$\beta$ on~$S$ gives a cut of order at most~$q$ by~\eqref{eq:move-marker}.
Give~$S$ the orientation of~$(S\cap A)\cup\{\beta\}$ and~$T$ that of~$T\cap A$, as illustrated in Figure~\ref{fig:lift}.

\begin{center}
\begin{minipage}{\linewidth}
\captionsetup{type=figure}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=ink,
    box/.style={draw=ink,line width=.55pt},
    cut/.style={draw=rust,line width=1.1pt},
    cutarrow/.style={-{Stealth[length=2mm]},draw=ink,line width=.65pt}]
  \fill[pale] (0,1) rectangle (4,2);
  \fill[teal!17] (2,1) rectangle (4,2);
  \draw[box] (0,0) rectangle (4,2);
  \draw[ink,dashed] (2,0)--(2,2);
  \draw[cut] (0,1)--(4,1);
  \node at (1,1.5) {$S\cap A$};
  \node[text=teal] at (3,1.5) {$S\cap B$};
  \node at (1,.5) {$T\cap A$};
  \node at (3,.5) {$T\cap B$};
  \node at (2,-.37) {Original cut};
  \draw[cutarrow] (4.22,1)--(4.93,1);
  \begin{scope}[xshift=5.15cm]
    \fill[pale] (0,1) rectangle (2,2);
    \fill[teal!17] (2,0) rectangle (4,2);
    \draw[box] (0,0) rectangle (4,2);
    \draw[ink,dashed] (2,1)--(2,2);
    \draw[cut] (0,1)--(2,1)--(2,0);
    \node at (1,1.5) {$S\cap A$};
    \node at (1,.5) {$T\cap A$};
    \node[text=teal] at (3,1) {$B$};
    \node at (2,-.37) {Move all of~$B$ to~$S$};
  \end{scope}
  \draw[cutarrow] (9.37,1)--(10.08,1);
  \begin{scope}[xshift=10.3cm]
    \fill[pale] (0,1) rectangle (3.4,2);
    \draw[box] (0,0) rectangle (3.4,2);
    \draw[cut] (0,1)--(3.4,1);
    \node at (1,1.5) {$S\cap A$};
    \node[draw=teal,circle,fill=teal!17,inner sep=2pt] at (2.65,1.5) {$\beta$};
    \node at (1.7,.5) {$T\cap A$};
    \node at (1.7,-.37) {Contract~$B$};
  \end{scope}
\end{tikzpicture}

\caption{If~$\lambda(S\cap B)\ge b$, we may move the cut across~$T\cap B$ without increasing its order.
We read the orientation from the cut on the right.}
\label{fig:lift}
\end{minipage}
\end{center}

\paragraph{Does the choice matter?}
If~$q<b$ and we may place~$\beta$ on~$S$, then~$\lambda(T\cap A)\le q<b$.
Since~$A$ is titanic, we must have~$\lambda(S\cap A)\ge b$.
Applying~\eqref{eq:move-marker} with~$A$ and~$B$ exchanged gives~$\lambda(T\cap B)\le q<b$.
Thus the placement is unique and the same side works for both contractions.

If both placements are possible, then~$b\le q<p$, so the marker is a small singleton.
Moving it from one side to the other keeps both sides low and preserves their orientations by the rule for the union of two small sides.

\paragraph{Why the lift is a tangle.}
For a low singleton in~$A$ we may put the marker outside the singleton.
A low singleton in~$B$ becomes either empty or a low singleton.
Thus no singleton is big.
Suppose that three big sides of~$E$ have empty intersection.
The three corresponding big sides after contraction can meet only in~$\beta$.
Each of them must therefore contain~$\beta$ for every allowed placement.
For each of our three sides~$S$ this means~$\lambda(B\setminus S)<b$.
But these three sets~$B\setminus S$ cover~$B$, contradicting titanicity.

\paragraph{Why we find every tangle.}
Take any tangle on~$E$.
Since two big sides must meet, we can name the sides of our cut so that~$B$ contains no big side.
Restrict the tangle to the cuts respecting~$B$.
This gives a tangle on~$A\cup\{\beta\}$, since~$B$ is small whenever it is low.

Consider again the placement on~$S$ in the picture.
The other side~$T$ loses~$T\cap B$.
This lost part is contained in a small side.
Indeed, if~$b<p$, we may take~$B$ itself.
If~$b\ge p$, then~$q<b$ and we saw above that~$\lambda(T\cap B)\le q$.
In this case~$T\cap B$ itself is small by our choice of~$B$.
Consequently~$T$ is small if and only if~$T\cap A$ is small, as both sets are low.
Lifting the restriction thus gives back the original tangle.

\paragraph{Replacing a marker in a witness.}
We need a short list of sets that tell us where to put~$\beta$.
For~$b>0$ run the decision tree of Lemma~\ref{lem:witness} on~$B$ with the family of all subsets of~$B$ of order less than~$b$.
No two of them cover~$B$, and the required minima with prescribed elements are computed by Section~\ref{sec:sfm}.
For~$b=0$ use the single set~$\varnothing$.
In either case we obtain at most~$4^b$ sets, which we call certificates.
In any division of~$B$ one part contains a certificate, and every part containing a certificate has order at least~$b$.

In the list for the contracted tangle keep each witness without the marker.
For each witness containing~$\beta$ replace~$\beta$ by each certificate in turn.
A low side containing one of the new witnesses is big, since we may place the marker there.
The unchanged witnesses work for either allowed placement.
Conversely, on any low cut put the marker on a side containing a certificate.
The big side after contraction contains a witness, which gives one of our listed witnesses in the original big side.

The new list has length at most~$4^{p+b}$.
We shorten it at once by running Lemma~\ref{lem:witness} again.
Indeed, a low set is small precisely when it avoids some listed witness.
To compute~$r(F)$ and~$L(F)$, find the greatest minimum separator of~$F$ from each listed witness disjoint from~$F$.
Among the low results take one of least order and then greatest size, using~$r(F)=p$ if there is none.
This finds~$L(F)$ whenever it exists, since~$L(F)$ avoids some witness and is the largest small minimizer.

Finally, two lists describe different tangles precisely when some witness from one list can be separated from some witness of the other by a cut of order below~$p$.
We test this by minimum separators and remove duplicates.
Hence at every step we pass on at most the number of lists in Lemma~\ref{lem:number}, each of length at most~$4^p$.

\subsection{Finding tangles on a small set of atoms}\label{sec:closure}

It remains to start the recursion when~$h\le 3^{w+1}$.
We first decide whether there is a tangle of order~$p\ge1$ in which a given list of low sets is small.
We give the argument in terms of the closure rule for small sides, using the duality lemma of Robertson and Seymour~\cite{rs} in the form given by Grohe and Schweitzer~\cite[Lemma~2.11]{gs-tangle}.
As in the branch-width algorithm of Oum and Seymour~\cite{ost}, we shall store only a small number of sets.
This will also allow us to construct a tree in Section~\ref{sec:width}.

Start with the prescribed sets, the empty set and all low singletons.
Whenever we have two sets, add every low subset of their union.
We claim that the desired tangle exists if and only if this rule never gives us~$E$.
One direction is clear, since all sets we obtain must be small.
For the other direction it helps to look at the way a set was obtained.

\paragraph{Making a derivation exact.}
We can write a derivation as a binary tree of low sets.
The leaves are starting sets and every internal node is covered by its two children.
We would like the children to form a disjoint union of their parent.
We can achieve this while allowing the root to grow and the leaves to shrink.
We use two simple changes.
\begin{itemize}
\item If two children overlap, remove their intersection from one of them without increasing its order, as allowed by~\eqref{eq:posi}.
Their union stays the same, and the smaller child is still covered by its own children if it has any.
\item If a child~$Y$ extends outside its parent~$Z$, shrink it to~$Y\cap Z$ whenever this does not increase its order.
Otherwise~$\lambda(Y\cup Z)<\lambda(Z)$ by~\eqref{eq:sub}, so we enlarge~$Z$ to~$Y\cup Z$.
Its children still cover it, and the enlarged set helps to cover its own parent.
\end{itemize}
Each change decreases the sum of all orders, or keeps that sum fixed and decreases the sum of all sizes.
Hence we reach an exact tree.
We may drop empty branches and suppress unary nodes.

\paragraph{Extending the small sides to a tangle.}
Suppose our closure omits~$E$.
Enlarge it to a maximal closed family~$\mathcal D$ of low sets omitting~$E$.
It contains at most one side of each low cut.
If some cut is still undecided, take a minimal side~$X$ of such a cut.
Every proper low subset of~$X$ is already decided.
It must belong to~$\mathcal D$, since otherwise its complement would belong to~$\mathcal D$ and force~$E\setminus X$ by closure.

By maximality there is a derivation of~$E$ from~$\mathcal D$ together with~$X$.
Make it exact.
Every leaf now belongs to~$\mathcal D$ or equals~$X$, since the leaves could only shrink.
Some leaf is~$X$, as otherwise~$\mathcal D$ would contain~$E$, and there is only one such leaf since~$X$ is nonempty and the leaves are disjoint.

Follow the path from the root to this leaf.
At each step the sibling of the next node belongs to~$\mathcal D$, as its whole subtree uses only leaves in~$\mathcal D$.
Starting with the empty set, add these siblings one by one.
Their union so far is always the complement of the current path node and hence low.
By closure we obtain~$E\setminus X\in\mathcal D$, a contradiction.
Thus every low cut is decided.
Three members of~$\mathcal D$ cannot cover~$E$, since the first two would force the complement of the third.
We have found the desired tangle.

\paragraph{A table of minimum separators.}
Even on~$3^{w+1}$ atoms there may be too many low sets to write down.
We group them into families, each described by at most~$2p$ atoms.
For every disjoint pair~$P,Q$ of size at most~$p$ each, let~$\mathcal L(P,Q)$ consist of all minimum separators of~$P$ from~$Q$.
Keep only the families of order below~$p$.

Every low set~$X$ lies in one of these families.
To see this, put~$i=\lambda(X)$ and start with~$P=\varnothing$.
As long as
\[
             \min_{P\subseteq Z\subseteq X}\lambda(Z)<i,
\]
the greatest minimizer is a proper subset of~$X$.
Add to~$P$ an atom of~$X$ outside this minimizer.
This strictly increases the minimum, so after at most~$i$ steps we reach~$i$.
Do the same in~$E\setminus X$ to obtain~$Q$.
For any separator~$Z$ of~$P$ from~$Q$, both~$X\cap Z$ and the complement of~$X\cup Z$ have order at least~$i$.
Hence
\[
 \lambda(Z)\ge\lambda(X\cap Z)+\lambda(X\cup Z)-\lambda(X)
             \ge i.
\]
Thus~$X\in\mathcal L(P,Q)$.

Keep one slot per family, initially empty.
When we insert a member of the family into an occupied slot, take its union with the old value.
This is again a member of the family.
Put each starting set into a slot for a family containing it.
We now repeat the following operation until no slot changes.

Take two occupied slots, possibly the same, with values~$U,V$, and a target family~$\mathcal L(P,Q)$.
Insert the greatest member of this family contained in~$U\cup V$, if there is one.
We find it by requiring the separator to lie in~$U\cup V$ and checking that the minimum order stays the same.

Every value in the table is derivable, since unions within one family stay low.
Conversely, when the table stops changing, every derivable set lies inside a slot value.
This follows by induction on its derivation, using at the last step a target family containing the set.
Thus the closure contains~$E$ precisely when some slot holds~$E$.
For~$h\ge2$ there are~$h^{O(p)}$ slots, each changing at most~$h+1$ times.
Even scanning all triples after each change takes only~$h^{O(p)}n^{O(1)}$ time, with an additional polynomial dependence on the length of the prescribed list.
The one-atom case is immediate.

\paragraph{Using the same table to list tangles.}
For each family~$\mathcal L(P,Q)$ take its greatest member~$Z(P,Q)$.
We claim that a tangle is determined by the orientations of these sets.
In fact we can read off the decision tree of Lemma~\ref{lem:witness} from them.

For~$|F|\le p$ consider all~$Z(F,Q)$ declared small.
If~$r(F)<p$, the complement of~$L(F)$ contains a witness~$Q$ of size at most~$p$.
Then~$L(F)$ separates~$F$ from~$Q$, and every low separator of~$F$ from~$Q$ is small.
It follows that the minimum order is~$r(F)$ and~$Z(F,Q)=L(F)$.
Thus among the small entries for~$F$ we take one of least order and then greatest size, just as when shortening a list in Section~\ref{sec:lift}.
If there is none, we put~$r(F)=p$.
These are all the queries the decision tree needs.
Fixing the order in which we choose atoms now gives the same witness list for all tangles agreeing on the table, so they are equal.

We now test feasibility with the empty list of prescriptions.
If a tangle exists, go through the sets~$Z(P,Q)$ in any fixed order.
At each set we try both orientations, prescribing the corresponding small side and continuing only if our test succeeds.
Each surviving prefix extends to a tangle, and each complete sequence gives exactly one tangle by the preceding argument.
Lemma~\ref{lem:number} bounds the number of surviving prefixes at each depth by~$O(h)$.
Thus the whole search, including the construction of the lists, takes time~$h^{O(p)}n^{O(1)}$, which is within~$\cost$ since~$h\le 3^{w+1}$ and~$p\le k+1$.

\paragraph{Completing the proof of Lemma~\ref{lem:queries}.}
The splitting recursion has linear size and each lift takes time~$\cost$, since~$b\le w=O(k)$ and we shorten the lists at every step.
For order zero we simply return the empty tangle.

For a fixed number of orientation requirements we try a witness in each required big side, using the complement when we require a small side.
In each trial these are just membership constraints in Section~\ref{sec:cutdp}.
This gives feasibility and optimization.
For the counts in Section~\ref{sec:metric} we use the cut algorithm directly, since a single side may contain several witnesses.

To list all solutions once each, fix the membership bits in succession and test whether each of the two possible choices extends to a solution.
To list only the optima we also require the original optimum to be reached.
Every surviving prefix extends to an output.
A depth-first traversal therefore costs time~$\cost$ between consecutive outputs, including the time to find the first and to certify that there are no more.

\subsection{Computing the initial rank decomposition}\label{sec:width}

We finish by deriving the graph case of the algorithm of Korhonen and Oum~\cite{ko}.
So far we have used a tree of small width to split the problem into smaller ones.
How can we start if we have no tree at all?
We add one vertex at a time.

To test whether the graph has rank-width at most~$k$, we start with a single edge whose leaves represent the first two vertices.
Given a tree of width at most~$k$ for the current induced graph, subdivide any edge and attach the next vertex as a leaf.
Each old cut gains at most one row or column and the new leaf has order at most one.
We now have a tree of width at most~$w=k+1$.
By Section~\ref{sec:titanic} we can reduce the question of width at most~$k$ to instances on at most~$3^{w+1}$ atoms.

On each of these instances run the closure computation of Section~\ref{sec:closure} with~$p=k+1$ and no prescribed small sides.
A tree of width at most~$k$ gives a derivation of~$E$ from low singletons by rooting the tree on an edge.
Conversely, if we derive~$E$, making the derivation exact gives such a tree.
It remains to explain how we produce the tree, since expanding a derivation from the table could repeat the same subtree many times.

For each occupied slot with value~$U$ we store a binary partition tree of a \emph{superset} of~$U$, with singleton leaves and all orders at most~$k$.
We allow a leaf labeled by the empty set for the empty tree.
The starting sets have such trees.
When deriving a low subset of the union of two slot values, put that subset at a new root over copies of the two stored trees.
Make this tree exact by the two changes in Section~\ref{sec:closure}.
The root can only grow, which explains why we allow supersets, and the leaves can only shrink.
After dropping empty branches and suppressing unary nodes the tree has at most~$h$ leaves, since they are disjoint singletons.
We do the same when taking the union with an old slot value.

Each update therefore starts with~$O(h)$ nodes.
The sum of their orders is~$O(hk)$ and the sum of their sizes is~$O(h^2)$ throughout, so the two changes take only polynomial time.
At a slot holding~$E$ the root must equal~$E$.
Suppressing its degree-two root when appropriate gives the desired branch tree.
We can now join the trees for the contractions as described in Section~\ref{sec:titanic}.

If an induced graph fails the test, the full graph has rank-width greater than~$k$, since restricting a rank decomposition only deletes rows and columns from its cuts.
We try the widths~$1,2,\ldots$ in turn until we find a decomposition.
The first successful width is the rank-width~$k$ of~$G$, and the total running time is~\mbox{$\cost$}.
\end{document}